\documentclass[a4paper,11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[textwidth=440pt,textheight=696pt,headheight=23pt,headsep=16pt,footskip=27pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathpazo}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newcommand{\unitdisk}{\mathbb{D}}
\newcommand{\limitshape}{\mathcal{B}_p}
\newcommand{\scaledshape}{\mu_p(e_0)\limitshape}
\newcommand{\haus}{d_{\mathrm H}}
\newcommand{\disklimit}{\haus\big(\scaledshape,\unitdisk\big)\longrightarrow 0}

\usepackage[final]{microtype}
\usepackage{graphicx,booktabs,enumitem,caption,xcolor,fancyhdr,titlesec,placeins}
\usepackage[bookmarksnumbered,unicode,breaklinks=true]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{173650}
\definecolor{sea}{HTML}{08695F}
\definecolor{muted}{HTML}{4E6171}
\hypersetup{pdftitle={Convergence of limit shapes for the chemical distance in 2D near-critical percolation},
  pdfauthor={Chang-Long Yao},pdfsubject={Site percolation on the triangular lattice},pdfkeywords={chemical distance, limit shape, percolation, pivotal measure},
  colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea}
\renewcommand{\headrulewidth}{0.28pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{muted!45}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\normalfont\Large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.25ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex minus .2ex}{.9ex}
\titlespacing*{\paragraph}{0pt}{1.25ex plus .4ex}{.65em}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\renewcommand{\P}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\cA}{\mathcal A}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\fig}[3]{\begin{figure}[!htb]\centering
\includegraphics[width=.987\linewidth]{figures/#1.pdf}
\caption{#3}\label{fig:#2}\end{figure}}
\newcommand{\absref}[2]{\hyperlink{cite.#1}{\textcolor{sea}{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Abstract}{abstract}
\begin{center}
{\fontsize{18.4}{22.8}\selectfont\bfseries\color{ink}
Convergence of limit shapes for the\\
chemical distance in 2D near-critical percolation\par}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\vspace{8pt}
{\centering\large\color{ink}Chang-Long Yao\footnote{%
\normalfont\footnotesize\color{black}State Key Laboratory of Mathematical Sciences,
Academy of Mathematics and Systems Science, Chinese Academy of Sciences,
Beijing 100190, China. E-mail: \href{mailto:deducemath@126.com}{deducemath@126.com}}\par}
\endgroup
\end{center}
\smallskip
\begingroup
\leftskip=12pt\rightskip=12pt\small
\noindent\textbf{Abstract.}
\absref{Ben}{Benjamini (2010)} made the following conjecture: Fix
$p>p_c$ and condition on the origin belonging to the infinite open
cluster. Consider the balls centered at the origin with radius $n$
for the graph distance on the infinite cluster. Then the limiting
shape of these balls becomes round as $p\downarrow p_c$. We prove
this conjecture for Bernoulli site percolation on the triangular lattice.

Our proof is inspired by the chains of clusters used by
\absref{Yao24}{Yao (2024)} in near-critical first-passage percolation
and by the networks of \absref{GPS18}{Garban, Pete and Schramm (2018)}
in constructing the near-critical scaling limit.
In the near-critical coupling, we use Poisson $\eps$-pivotal sites
to glue critical open clusters together to obtain a cutoff infinite cluster.
Using the results of
\absref{DMMY}{{\DJ}ankovi\'c, Markering, Miller and Yuan (2026)}
on critical chemical distance, we show that the cutoff has little effect
on chemical distances between suitably chosen gluing sites when
$\eps$ is small, uniformly for fine meshes. For fixed sufficiently small
$\eps$, we show that the appropriately normalized distances between
these gluing sites converge in distribution to a rotation-invariant
limit as the mesh tends to zero. We then use these results to
establish the asymptotic rotational invariance of the limit shape.
\par
\endgroup
\section{Introduction and main results}\label{sec:intro}

Consider Bernoulli site percolation on the triangular lattice $\T$,
generated by $e_0=(1,0)$ and $e_1=(1/2,\sqrt{3}/2)$. Sites at Euclidean
distance one are neighbors. Each site is open independently with
probability $p$. The \emph{chemical distance} $D_p(x,y)$ is the minimum
number of edges in an open path from $x$ to $y$, with value $+\infty$
if no such path exists.

For $p>p_c=1/2$ there is almost surely a unique infinite open cluster
$\cC_\infty(p)$. Condition on $0\in\cC_\infty(p)$ and let
$\mathcal R_p(N)=\{x:D_p(0,x)\le N\}$. The shape theorem gives
\[
 N^{-1}\mathcal R_p(N)\ \xrightarrow[N\to\infty]{\mathrm{a.s.}}\
 \limitshape=\{x\in\R^2:\mu_p(x)\le 1\}
\]
in Hausdorff distance, where $\mu_p$ is a deterministic norm.
This is the site analogue of the shape theorem of Garet and Marchand
\cite{GM04} for Bernoulli bond percolation on $\Z^d$.
Lemma~\ref{lem:fixedmesh} gives the version used here.
In any unit direction $e$, the time constant $\mu_p(e)$ is the
asymptotic cost in steps per unit displacement. Thus the radius of
$\limitshape$ in direction $e$ is $1/\mu_p(e)$.

At $p=1$ the limit shape is a regular hexagon. How much of the
lattice anisotropy remains as $p$ decreases to $p_c$? Multiplying
$\limitshape$ by $\mu_p(e_0)$ sets its radius along the positive
$x$-axis to one. Write $|\cdot|$ for the Euclidean norm,
$\unitdisk=\{x\in\R^2:|x|\le1\}$ for the closed unit disk and
$\haus$ for Hausdorff distance.

\begin{theorem}[Convergence to the disk]\label{thm:shape}
As $p\downarrow p_c$,
\begin{equation}\label{eq:shape}
 \sup_{|e|=1}\left|\frac{\mu_p(e)}{\mu_p(e_0)}-1\right|
 \longrightarrow0,\qquad
 \disklimit .
\end{equation}
\end{theorem}

Benjamini \cite[pp.~2177--2178]{Ben} posed the question for Bernoulli
bond percolation on the square lattice. Theorem~\ref{thm:shape} answers
the corresponding question for site percolation on $\T$.
See Figure~\ref{fig:sample} for an illustration of chemical balls at $p=0.52$.

\begin{figure}[!htb]
\centering
\includegraphics[width=.545\linewidth]{figures/sample.pdf}
\caption{Simulated chemical balls at $p=0.52$ after $3{,}000$, $6{,}000$,
$9{,}000$ and $12{,}000$ steps, from dark to light. The dashed circle about $0$
has radius $\max_{x\in\mathcal R_p(12{,}000)} x\cdot e$ averaged over
$360$ equally spaced directions $e$ before $16\times16$ color averaging.}\label{fig:sample}
\end{figure}

\subsection{Related work}

\paragraph{Chemical distance at fixed density.}
For supercritical Bernoulli bond percolation on $\Z^d$, Antal and
Pisztora \cite{AP} obtained an exponential upper bound for abnormally
long connections. Garet and Marchand \cite{GM04} proved a shape theorem
and subsequently established two-sided large deviations \cite{GM07}.
Write $\P_p$ for the law of their bond model, $D$ for its chemical
distance and $\mu_p^{\mathrm{bond}}$ for its time constant. For each
$p$ above the bond threshold and each $\eps>0$, there are $c,C>0$
such that
\[
 \P_p\left(0\leftrightarrow x,\
          \left|\frac{D(0,x)}{\mu_p^{\mathrm{bond}}(x)}-1\right|\ge\eps\right)
 \le C e^{-c\|x\|_1},\qquad x\ne0 .
\]
Here $0\leftrightarrow x$ means that an open path joins $0$ to $x$,
and $\|\cdot\|_1$ is the $\ell^1$ norm.
They also obtained an exponential bound for a fixed positive Hausdorff
deviation of the rescaled chemical ball from its limit shape, conditional
on the origin lying in the infinite cluster \cite[Theorem~1.7]{GM07}.
Our question concerns how the norm itself changes as $p\downarrow p_c$.

\paragraph{Critical geometry and the near-critical coupling.}
Smirnov's theorem \cite{Smirnov} identifies the conformally invariant
limit of crossing probabilities. Camia and Newman \cite{CN,CNSLE}
proved convergence of the exploration path to Schramm--Loewner
evolution with parameter $6$ ($\mathrm{SLE}_6$) and
constructed the full scaling limit of the interfaces, described by
the nested conformal loop ensemble $\mathrm{CLE}_6$. Camia, Conijn and Kiss \cite{CCK} studied the
scaling limit of the clusters as sets with measures.
The near-critical estimates and scaling relations of Kesten
\cite{Kesten}, together with the arm exponents of Smirnov and Werner
\cite{SW}, imply that the correlation length in lattice units is
$|p-p_c|^{-4/3+o(1)}$ as $p\to p_c$. For definiteness, for $p>p_c$,
we define the correlation length $L(p)$ to be the smallest positive
integer $n$ for which the probability of an open left-to-right crossing
of $[0,2n]\times[0,n]$ is at least $1-\eps_0$, where $\eps_0>0$ is a
fixed sufficiently small constant. A crossing is a curve in the rectangle
covered by open hexagons. The usual definitions with
fixed aspect ratios and small tolerances give comparable lengths
\cite{Nolin}. For $p$ sufficiently close to $p_c$, the
Russo--Seymour--Welsh (RSW) bounds for fixed aspect ratios and the
comparisons with critical arm probabilities hold uniformly up to
any fixed multiple of $L(p)$.

Garban, Pete and Schramm (GPS) constructed pivotal measures
\cite{GPS13} and used Poisson marks to build the scaling limit of
the coupled near-critical configurations \cite{GPS18}. Their networks
encode the changes in macroscopic connectivity caused by the marks.
A related construction appears in their work on the minimal spanning
tree and invasion percolation \cite{GPSmst}. Yao \cite{Yao26} used
enhanced networks and cluster chains to obtain the near-critical
loop-ensemble limit.

\paragraph{Intrinsic metrics and first-passage percolation.}
Aizenman and Burchard \cite{AB} gave a strictly superlinear lower bound
on the length scale of critical crossings. Miller and Yuan \cite{MY}
constructed and characterized the conformally covariant geodesic
metric on non-simple CLE gaskets. For critical site percolation on
$\T$, {\DJ}ankovi\'c, Markering, Miller and Yuan (DMMY) \cite{DMMY}
proved convergence of the normalized graph metrics to the geodesic
$\mathrm{CLE}_6$ metric together with the projections to the plane.
They also proved existence of the chemical distance exponent
$d_{\min}$. The projections matter here because the endpoints on a
cluster are selected by its contacts with marked sites.

In a recent preprint, Yao (2026) \cite[Section~1.5.4]{Yao26} suggested
that extending the metric convergence of DMMY to the near-critical
regime could help prove Benjamini's conjecture. We need only part of
such an extension. We identify the joint limit of distances between
finitely many suitably chosen points and then compare these distances
with the cost of traveling arbitrarily far.

For Bernoulli first-passage percolation, Chayes, Chayes and Durrett
\cite{CCD} related the time constant to the correlation length of the
zero-time clusters. On $\T$, Yao \cite[Theorem~1.1]{Yao24} proved
that when sites have time zero with probability $p<p_c$ and time one
otherwise, the limit shape divided by the near-critical length scale
converges to a Euclidean disk as $p\uparrow p_c$. We explain the role
of chains of clusters in both proofs in Section~\ref{sec:strategy}.

\subsection{The coupling and the two normalizations}\label{sec:coupling}

From now on $n$ sets the mesh $\eta=1/n$. Each edge of $\eta\T$
has Euclidean length $\eta$ and costs one step. A site with lattice
coordinates $(i,j)$ has position $\eta(i e_0+j e_1)$ in the plane.
Unless a metric is specified, $\dist$ and $\diam$ refer to Euclidean
distance and diameter. We use the open disks
$B(x,r)=\{y:|y-x|<r\}$ and $B_r=B(0,r)$, so $\overline{B_1}=\unitdisk$. Let $\omega^0$ be critical site percolation with open
set $O_0$. We call its open components \emph{critical clusters}.
For an open graph $G$, write $D_G$ for its graph distance in steps
($+\infty$ if no path exists) and $\cC_\infty(G)$ for its infinite component when this exists and is
unique. We use $\P$ and $\E$ for probability and expectation under
the coupling below.
We write $v\sim w$ for neighboring sites, $\#A$ for the cardinality
of a set, $\ind_E$ for the indicator of an event and $a\wedge b$
for $\min\{a,b\}$. The letters $c,C$ denote positive constants which may change from
line to line. We write $f\lesssim g$ for $f\le Cg$ and $f\asymp g$
for two-sided comparison. Subscripts indicate permitted dependencies.
In scale choices $s\ll h$ means that $s/h$ is taken sufficiently small.

\paragraph{Importance and clocks.}
Starting at criticality, we increase the density by opening sites over time. The cutoff keeps
only updates visible at a prescribed scale. We denote the cutoff
by $\delta$ (the $\eps$ of the abstract) and a cutoff tending to zero
with the mesh by $\eps_n$.
An arm is a monochromatic path between the boundaries of an annulus.
Let $\alpha_4(u,v)$ denote the critical probability of four disjoint
arms of alternating colors between scales $u$ and $v$, with the mesh
suppressed. For a site $z$ let $Z^0(z)$ be the largest radius reached in $\omega^0$
by four such arms starting at distinct neighbors of $z$ and avoiding
$z$. We use the first exits from open disks, and put $Z^0(z)=0$ when
there are no such arms. A site with $Z^0(z)\ge\delta$ is
\emph{$\delta$-important}. We also call such a site a $\delta$-pivotal. This scale-based
definition requires no preassigned crossing event.
Use the convention $\alpha_4(\eta,R)=\P(Z^0(0)\ge R)$.

Independently of $\omega^0$, give each site $v$ a Poisson clock of rate
$r_\eta$, with first ring $\tau_v$, and an independent uniform priority
$U_v$ on $(0,1)$. All these variables are independent across sites. Set
\begin{equation}\label{eq:rate}
 r_\eta=\frac{\eta^2}{\alpha_4(\eta,1)},\qquad
 \cM_n(\lambda,\delta)=\{v:\tau_v\le\lambda,\ Z^0(v)\ge\delta\}.
\end{equation}
For $\lambda\ge0$, the full graph $F_n(\lambda)$ and the cutoff graph
$H_n(\lambda,\delta)$ are the induced nearest-neighbor graphs on
\[
 O_0\cup\{v:\tau_v\le\lambda\}
 \quad\text{and}\quad
 O_0\cup\cM_n(\lambda,\delta),
\]
respectively. Thus the full configuration is independent site percolation
of density
\[
 p_n(\lambda)=1-\tfrac12\exp(-\lambda r_\eta).
\]
We call every element of $\cM_n(\lambda,\delta)$ a \emph{mark}.
An initially closed mark is a \emph{bridge}. Opening it can join
distinct critical clusters or create a shortcut between two parts of
the same cluster. Initially open marks serve as possible endpoints
and simplify the counting of clock rings. Their removal from the
update rule leaves both graphs and their distances unchanged.

\paragraph{Distance units.}
We use the graph-distance normalization of \cite[(3.4)--(3.5)]{DMMY}.
Condition on the DMMY rhombus event recalled in Section~\ref{sec:surgery}.
Along a simple open left-to-right crossing, take the first and last
sites adjacent to both closed crossing clusters. Let $X_n$ have the
conditional law of their graph distance within the rhombus. Every such
crossing selects the same two sites. Use the same tail probability
$\mathfrak p=p(1/4)$ as in \cite[Section~3.2.4]{DMMY}. Then
\begin{equation}\label{eq:q}
 q_n=\inf\{u:\P(X_n\le u)\ge 1-\mathfrak p\},\qquad
 d=d_{\min},\qquad q_n=n^{d+o(1)},\quad d>1 .
\end{equation}
A path of $k$ edges has normalized length $k/q_n$. The rate $r_\eta$
sets the scale for changes of density, while $q_n$ sets the scale for
travel within a critical cluster. Appendix~\ref{app:scale} explains how
we compare $q_n$ across meshes and which conclusions are independent
of its precise normalization.

\subsection{Common endpoints and the cutoff estimate}

Removing a bridge may disconnect an endpoint from the infinite cluster.
To compare distances between the same two sites, we choose both
endpoints in an infinite cluster present throughout the comparison.
Fix $0<\lambda_{\rm r}<\Lambda$ and take $\delta_0>0$ sufficiently
small. Using the same critical sample and clocks, set
\[
 H_{\rm r}=H_n(\lambda_{\rm r},\delta_0),\qquad
 \cM_{\rm r}=\cM_n(\lambda_{\rm r},\delta_0),\qquad
 \cA_n=\cM_{\rm r}\cap\cC_\infty(H_{\rm r}).
\]
We call the elements of $\cM_{\rm r}$ \emph{reference marks} and
those of $\cA_n$ \emph{common marks}. For every sufficiently fine mesh the reference graph almost surely has
a unique infinite cluster (Lemma~\ref{lem:reference}). For
$\lambda\ge\lambda_{\rm r}$ and $0<\delta\le\delta_0$,
\[
 H_{\rm r}\subseteq H_n(\lambda,\delta)\subseteq F_n(\lambda).
\]
The two larger graphs also have unique infinite clusters containing
the reference cluster, by the surrounding circuits of
Lemma~\ref{lem:reference}. Thus all three distances are finite on $\cA_n$.
The gluing sites used as endpoints in the abstract are these common
marks. They include initially open sites as well as bridges. At a given
mesh the endpoint set stays fixed as the time and cutoff vary in the
indicated ranges. Newly eligible bridges can be used anywhere along the path.

For $x\in\R^2$ let the \emph{anchor} $a_n(x)$ minimize $|z-x|+U_z$
over $z\in\cA_n$, breaking ties by the smaller $U_z$. The penalty $U_z$ can move the choice at most one unit
farther from $x$ than a nearest mark in $\cA_n$. The priorities are
almost surely distinct, so the rule works simultaneously for all $x$.
For each fixed $x$ the minimum is almost surely unique, also in the limit.

\begin{theorem}[Stability at common marks]\label{thm:cutoff}
Fix $0<A<\infty$ and the reference parameters as above. For any deterministic
$\lambda_n\in[\lambda_{\rm r},\Lambda]$ and $\eps_n>0$ with
$\eps_n\to0$, write $F=F_n(\lambda_n)$ and $H=H_n(\lambda_n,\eps_n)$.
Then, as $n\to\infty$,
\begin{equation}\label{eq:cutoff}
 \max_{a,b\in\cA_n\cap B_A}\frac{D_H(a,b)-D_F(a,b)}{q_n}
 \xrightarrow{\P}0,\qquad
 \max_{\substack{a,b\in\cA_n\cap B_A\\a\ne b}}
 \left|\frac{D_H(a,b)}{D_F(a,b)}-1\right|\xrightarrow{\P}0 .
\end{equation}
An empty maximum is zero. The window restricts only the endpoints.
\end{theorem}

For each prescribed error, the probability of exceeding it tends
to zero uniformly over deterministic times in $[\lambda_{\rm r},\Lambda]$
as both the cutoff and the mesh tend to zero. Otherwise a sequence
of exceptions would contradict \eqref{eq:cutoff}. The maxima in
\eqref{eq:cutoff} range over pairs in a fixed random set. Uniformity
in time concerns the error probabilities at deterministic times.
We take no supremum over time inside the probability.

For $\lambda_n\to\lambda>\lambda_{\rm r}$ and a fixed cutoff
$0<\delta\le\delta_0$, the normalized distances between finitely many
anchors have a joint limit invariant under all rotations
(Theorem~\ref{thm:network} and Lemma~\ref{lem:anchors}). The limiting
distances decrease as the cutoff decreases. Theorem~\ref{thm:cutoff}
identifies their limit with the finite-dimensional scaling limit for the
full graph. Since we can choose $\lambda_{\rm r}$ below any positive
$\lambda$, the argument in Section~\ref{sec:longrange} gives, for
every $\lambda_n\to\lambda>0$,
\begin{equation}\label{eq:scalesummary}
 \sup_{|e|=1}\left|
 \frac{n}{q_n}\mu_{p_n(\lambda_n)}(e)-c(\lambda)\right|\longrightarrow0
 \quad\text{for some }0<c(\lambda)<\infty .
\end{equation}
Comparing two densities on the same sequence of meshes then gives
regular variation of the time constant with exponent $-4(d-1)/3$
(Corollary~\ref{cor:power}).

\begin{remark}[The metric limit for fixed $\lambda>0$]\label{rem:metric}
We record here a result of a separate manuscript on the metric
limit of the entire infinite cluster. Its proof requires additional
estimates for vertices disconnected by the cutoff. We do not use
this result in the proof of Theorem~\ref{thm:shape}.
Give each edge of the infinite cluster of $F_n(\lambda)$ length $1/q_n$,
extend the planar projection linearly along edges and give each vertex mass $[n^2\pi_1(1,n)]^{-1}$, where $\pi_1(1,n)$ is the
critical open one-arm probability to distance $n$ in lattice units.
The resulting spaces converge in distribution to a limit
$\mathcal X_\lambda=(X_\lambda,D_\lambda,\pi_\lambda,m_\lambda)$
that is unique in law, unbounded, proper and geodesic. The comparison is local in planar disks and includes both the projection
and the measure. Distances are measured in the full cluster.
For every $a>0$ and every planar rotation $R$ about the origin,
\[
 \bigl(X_\lambda,a^{d_{\min}}D_\lambda,aR\circ\pi_\lambda,
        a^{91/48}m_\lambda\bigr)
 \ \stackrel{\mathrm{law}}{=}\ \mathcal X_{a^{-3/4}\lambda}.
\]
Conditioning on the origin belonging to the infinite cluster and
taking it as the root gives convergence on bounded intrinsic balls,
with the planar projection. This rooted limit has the Palm law of
$m_\lambda$, with the projection centered at the root and the measure
then forgotten.
The same covariance holds for this limit. Taking $a=1$ gives rotation
invariance of both laws.
\end{remark}

\section{Proof strategy and pivotal normalization}\label{sec:strategy}

\subsection{From a chain of clusters to a chain of marked sites}

Our proof is inspired by the chains of clusters in Yao's analysis of
near-critical first-passage percolation \cite[Section~4]{Yao24}.
In that continuum model, travel inside a
zero-time cluster is free, and changing clusters at a point of
contact costs one unit. Thus a chain $\Gamma=(C_0,\ldots,C_k)$
of distinct clusters with consecutive clusters touching has cost $k$.
Replacing each cluster by a vertex preserves the entire optimization.
In Figure~\ref{fig:chains}(a), for example, the passage time from $A$
to $R$ is the graph distance between the corresponding vertices.

\begin{figure}[p]
\centering
\includegraphics[width=.985\linewidth]{figures/chains.pdf}
\caption{Two paths and their auxiliary graphs.
\textup{(a)} The seven numbered contacts give a shortest chain from
$A$ to $R$. Each edge costs one.
\textup{(b)} The lattice path from $a$ to $b$ visits $A,B,C,B,A,D$ in order.
The ring at $s$ marks an initially open site, and the seven diamonds
are bridges. Dashed guides align the eight marks with their vertices
below. Thick edges trace the portion from $s$ to $5$. Each label counts the steps between
ports on a minimizing island, before division by $q_n$. Crossings of
drawn edges are not vertices.}\label{fig:chains}
\end{figure}
\FloatBarrier

For chemical distance, much of the journey may take place inside a
single cluster. Two sites on opposite sides of a narrow gap may be
far apart along the cluster, yet opening just one site can bring
them within two steps of each other. To keep track of such shortcuts
we must record where a path enters and leaves each cluster.

\paragraph{What the network records.}
As in GPS \cite{GPS18}, we start with the critical configuration and
retain the marks at a fixed cutoff. Think of each critical open
cluster as an \emph{island}. In Figure~\ref{fig:chains}(b), $B$ lies
in a hole of $A$, and $C$ lies in a hole of $B$. The path visits
$B$ twice and $A$ twice, each time through different sites.
The sites $a,b$ are ordinary endpoints. Each of the eight marked
sites has four alternating arms to a radius of four lattice spacings.

We take the marks as vertices of the auxiliary graph. A \emph{port}
of a mark $z$ on an island is a site of that island equal or adjacent
to $z$. Two marks sharing an island are joined by an edge. Its weight
is the shortest distance within that island between their ports,
minimized over all shared islands and divided by $q_n$
(see \eqref{eq:ports}). Realizing a chain of $k$ marks costs at most
$2(k-1)$ extra steps to attach the ports. Restrict the marks to a bounded
window, allowing critical paths to leave it. At fixed cutoff the number
$K$ of marks is tight and with high probability no two are adjacent.
On this event the network distance between connected marks differs
from their normalized lattice distance by at most $2(K-1)/q_n$,
since a minimizing chain can be taken simple (see \eqref{eq:stepgap}).

\paragraph{Two successive minimizations.}
In Figure~\ref{fig:chains}(b), the shortest passage
between the ports of $2$ and $3$ takes $24$ steps in $B$ and $18$ in
$C$. The edge therefore has weight $18/q_n$.

For marks $1$ and $4$, the passage through $B$ takes $47$ steps and
the one through $A$ takes $57$. The graph keeps the cheaper choice
for each pair. It can be nonplanar. Indeed the five marks $s,1,4,5,6$
all meet $A$ and hence span a copy of $K_5$.

We must still minimize over chains of marks. In units of $1/q_n$ the
highlighted chain from $s$ to $5$ costs
\[
   9+14+18+15+15=71 .
\]
Skipping mark $2$ gives the chain $s,1,3,4,5$, of cost
$9+31+15+15=70$. This is optimal. Assign to $s,1,\ldots,7$ the values
$0,9,23,40,55,70,34,50$, respectively. Along every edge the absolute
change is at most its label, so any chain from $s$ to $5$ costs at
least $70$. The direct edge costs $73$.
In fact the edge weights can violate the triangle inequality, since
successive passages may use different ports of a mark. Going from
$1$ to $4$ via $3$ costs just $31+15<47$.

\paragraph{What changes when we count every step?}
The table compares just the part from $s$ to $5$. Each passage in
these three routes uses one step at each end to
attach the chosen port to its mark. Even at $s$, the minimizing
port for each route is a neighbor of $s$. Minimizing the sum of edge labels
and minimizing the number of lattice steps can give different routes.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Marks in order & Sum of labels & Attachment steps & Lattice steps\\
\midrule
$s,1,2,3,4,5$ (highlighted) & 71 & 10 & 81\\
$s,1,3,4,5$ & 70 & 8 & 78\\
$s,5$ (through $A$) & 73 & 2 & 75\\
\bottomrule
\end{tabular}
\end{center}
Breadth-first search on the open sites gives lattice distance $75$
from $s$ to $5$. After division by $q_n$, the gap from the network
minimum is $(75-70)/q_n$. In general, at fixed cutoff in a bounded
window, this gap vanishes in probability by \eqref{eq:stepgap}.

\subsection{From local changes to long paths}

The proof has to connect two limits. The scaling limit describes
distances between points in a fixed window as the mesh tends to zero. The time
constant describes travel over arbitrarily large distances at a
fixed mesh. Figure~\ref{fig:flow} shows how we pass from one to the
other. The key is an estimate that holds for every deterministic
sequence of travel distances tending to infinity.

\begin{figure}[!htbp]
\centering
\begingroup%
\definecolor{flowblue}{HTML}{22527D}%
\definecolor{flowrust}{HTML}{9E421C}%
\newcommand{\flowheading}[2]{{\color{#1}\fontsize{10.3}{11.8}\selectfont\bfseries #2}}%
\newcommand{\flowcite}[2]{\hyperref[#2]{#1~\ref*{#2}}}%
\begin{tikzpicture}[
 x=1pt,y=-1pt,
 box/.style={align=center,draw=#1!49!white,fill=#1!4!white,line width=.62pt,
   rounded corners=3.5pt,inner xsep=3pt,inner ysep=4pt,outer sep=0pt,
   text=ink,font=\fontsize{9.45}{11.6}\selectfont},
 half/.style={minimum width=211pt,minimum height=50pt},
 link/.style={-{Stealth[length=5pt,width=4.5pt]},line width=.88pt,draw=ink!85,
   shorten <=.6pt,shorten >=1.3pt}
]
\node[box=sea,half] (cut) at (0,0) {
  \flowheading{sea}{Cutoff error}\quad\flowcite{Theorem}{thm:cutoff}\\[2pt]
  Repair the path between common marks.\\
  Bound the cost of all detours together.};
\node[box=flowblue,half] (net) at (225,0) {
  \flowheading{flowblue}{Network limit}\quad\flowcite{Theorem}{thm:network}\\[2pt]
  Match the marks across cutoffs.\\
  Take the joint limit of the edge weights.};
\node[box=sea,minimum width=406pt,minimum height=63pt] (anchors) at (112.5,71) {
  \flowheading{sea}{Distances between prescribed anchors}\quad\flowcite{Lemma}{lem:anchors}\\[2pt]
  Two circuits bound the error in a finite test for infinite-cluster membership
  \hyperref[eq:labeltest]{(\ref*{eq:labeltest})}.\\
  At cutoff $\delta_j$, distances divided by $q_n$ converge in law to $T_j$.\\
  As $j\to\infty$, $T_j\downarrow T_*$. The cutoff estimate identifies $T_*$ as the full-graph limit.};
\node[box=sea,minimum width=406pt,minimum height=51pt] (time) at (112.5,142) {
  \flowheading{sea}{A common cost per unit length}\quad\hyperref[eq:king]{Equation~(\ref*{eq:king})}\\[2pt]
  Subadditivity and ergodicity give $T_*(0,me)/m\longrightarrow c(\lambda)$ as $m\to\infty$.\\
  Rotation invariance makes this limit independent of the unit vector $e$.};
\node[box=flowblue,half] (upper) at (0,207) {
  \flowheading{flowblue}{Upper bound in expectation}\\[2pt]
  Join prescribed anchors along a line.\\
  Add the expected costs of the segments.};
\node[box=flowrust,half] (lower) at (225,207) {
  \flowheading{flowrust}{Lower bound in probability}\\[2pt]
  Use short circuits to connect exits to anchors.\\
  Rule out routes with too many fast blocks.};
\node[box=flowblue,minimum height=54pt,minimum width=406pt] (length) at (112.5,274) {
  \flowheading{flowblue}{Long paths on the lattice}\quad\flowcite{Proposition}{prop:long}\\[2pt]
  For every deterministic $L_n\to\infty$ and $|e_n|=1$,\\[1pt]
  $D_{F_n(\lambda_n)}(a_n(0),a_n(L_ne_n))/(L_nq_n)\longrightarrow c(\lambda)>0$ in $L^1$.};
\node[box=sea,minimum width=436pt,minimum height=67pt,fill=sea!8!white,draw=sea!65!white] (disk) at (112.5,349) {
  \flowheading{sea}{From the time constant to the disk}\quad\flowcite{Lemma}{lem:fixedmesh} and \flowcite{Theorem}{thm:shape}\\[2pt]
  Taking $L_n$ large enough at each mesh gives $(n/q_n)\mu_{p_n(\lambda_n)}(e_n)\longrightarrow c(\lambda)$.\\
  Along subsequences with $p=p_n(\lambda_n)$, the radius $\mu_p(e_0)/\mu_p(e_n)$ tends to $1$.\\[3pt]
  {\normalsize $\disklimit\quad\text{as }p\downarrow p_c.$}};
\draw[link] (cut.south) -- ([xshift=-88pt]anchors.north);
\draw[link] (net.south) -- ([xshift=88pt]anchors.north);
\draw[link] (anchors.south) -- (time.north);
\draw[link] ([xshift=-88pt]time.south) -- (upper.north);
\draw[link] ([xshift=88pt]time.south) -- (lower.north);
\draw[link] (upper.south) -- ([xshift=-88pt]length.north);
\draw[link] (lower.south) -- ([xshift=88pt]length.north);
\draw[link] (length.south) -- (disk.north);
\end{tikzpicture}%
\endgroup
\caption{Route to Theorem~\ref{thm:shape}. Here $\lambda_n\to\lambda>\lambda_{\rm r}$.
The cutoff levels are $\delta_j=2^{-j}\delta_0$ and the anchors are
the same at every level. The travel distance $L_n$
is measured in the rescaled plane, whereas the correlation length $L(p)$
is measured in lattice units.}\label{fig:flow}
\end{figure}

\paragraph{How much can small shortcuts save?}
Raise the cutoff from $r$ to $2r$ and delete the corresponding bridges
one at a time. Whenever the current path uses a deleted site, try to
reconnect its two neighbors in a box of size $Kr$. If the attempt
fails, double the box and try again. We pay only for the first
successful detour.

The difficulty is that a shortest path can seek out the most useful
bridges. We therefore count possible detours in the entire window
before choosing a path. For a crossing with free endpoints we restrict
deletions to a band away from both ends. At a site on the path in this
band, the two portions of the path give disjoint open arms across
the surrounding annulus. For some $\zeta>0$ with
$2\zeta<d-1$, the expected number of candidates is $O(r^{-1-\zeta})$
and, with high probability, each detour found on the first attempt
costs $O(r^{d-\zeta})$ in normalized units. The product $O(r^{d-1-2\zeta})$ is summable
over dyadic scales. A larger
detour requires a failed attempt at the preceding scale. Such a
failure forces four alternating arms in an intermediate configuration.
The GPS stability estimate bounds how often this can happen, and
the DMMY estimates bound the cost of each detour. Section~\ref{sec:surgery}
combines these bounds in \eqref{eq:budget}.

For an annulus crossing we can trim the path at both ends.
Lemma~\ref{lem:escape} uses this comparison to exclude long journeys
at very small cost. For two prescribed endpoints we use the same
detour estimates again. Two critical open arms at each common
mark allow the argument to continue all the way to the endpoints
(Section~\ref{sec:endpoints}).

\paragraph{How do the edge weights converge?}
We must keep the marks and the intrinsic distances on the same
critical sample. A further difficulty is that convergence of the
projected clusters supplies points \emph{near} a mark, while an edge
requires actual ports. In Section~\ref{sec:network} we first allow
a small mismatch, charging $\ell$ times its Euclidean size. A
five-arm estimate controls the probability that a critical open path
starting near a mark escapes a small disk without meeting either open
arm of the mark. If the path meets an arm, we can follow it back to a
port. The critical H\"older estimate then bounds the length of the shortest connection.
We let the mesh tend to zero at fixed $\ell$ and then send $\ell$ to infinity.

\paragraph{Why do all directions have the same limiting cost?}
At the cutoffs $\delta_j=2^{-j}\delta_0$ the limiting distances between
anchors decrease to a stationary random semimetric $T_*$
(Lemma~\ref{lem:anchors}). Subadditivity and ergodicity give a
deterministic cost per unit length along each ray. Rotation invariance
makes this cost the same for all rays.

To recover this constant on the lattice, we obtain an upper bound by
joining prescribed anchors along a line. The lower bound is subtler.
A geodesic chooses its own exit from each block. Short circuits around
a finite set of possible exits let us connect the path to prescribed
anchors at small extra cost. We can then count the possible sequences
of blocks and exclude paths that cross too many of them too quickly.
The resulting comparison holds for \emph{every} deterministic sequence $L_n\to\infty$
(Proposition~\ref{prop:long}). We may therefore take $L_n$ large
enough at each mesh to recover the fixed-mesh norm, giving
\eqref{eq:scalesummary}.

\FloatBarrier
\subsection{Euclidean cutoffs and the GPS clock}

The GPS clock uses a square to measure the reach of four arms.
For rotation invariance it is convenient to use a disk. We now
relate the two clocks and identify how our clock scales under
dilations.
Write $a_\eta$ for the four-arm probability from the central hexagon
to the boundary of the square of half-side one, with unrestricted
landing points as in \cite[Section~4.5]{GPS13}. Put
$b_\eta(R)=\P(Z^0(0)\ge R)$ and $b_\eta=b_\eta(1)$. Here we allow
arbitrary positive meshes.

\begin{lemma}\label{lem:rate}
There is a constant $k_4\in(0,\infty)$ such that, for fixed $R>0$,
\[
 \frac{b_\eta}{a_\eta}\longrightarrow k_4,\qquad
 \frac{b_\eta(R)}{b_\eta}\longrightarrow R^{-5/4},\qquad
 \frac{r_{\eta/R}}{r_\eta}\longrightarrow R^{-3/4}
 \quad\text{as }\eta\downarrow0 .
\]
\end{lemma}

\begin{proof}
Fix $0<h<1/8$. For $v\in B_{hR}\cap\eta\T$ let $P_\eta(v,R)$ be the
probability of four alternating arms from the neighbors of $v$ to
the fixed outer circle $\partial B_R$. Let $m_h(R)$ be the limit of
the average of $P_\eta(v,R)/a_\eta$ over these sites. To see that it
exists, use the pivotal measure for the annulus of radii $R/2,R$,
restricted to $B_{hR}$, in \cite[Theorem~4.3]{GPS13}. Its expected
mass on the lattice is $\eta^2\sum_v P_\eta(v,R)/a_\eta$.
The disk boundary has zero limiting mass by the one-point estimate.
The masses are uniformly integrable by the two-point bound of
\cite[Section~4]{GPS13}. Indeed for sites at separation $s$ the joint
probability is at most $C_R a_\eta\alpha_4(\eta,s)$ for small $s$,
by disjoint annuli and quasi-multiplicativity. After normalization the
kernel is bounded by $C_R s^{-5/4-\theta}$ with $0<\theta<3/4$,
which is locally integrable. The diagonal term is bounded as well.
Divide the limiting expectation by
$\lim_{\eta\to0}\eta^2\#(B_{hR}\cap\eta\T)=2\pi h^2R^2/\sqrt3$.
The pivotal measure scales with exponent $3/4$ by
\cite[Theorem~6.1]{GPS13}. It follows that
$m_h(R)=R^{-5/4}m_h(1)$.

Put $R_-=(1+2h)^{-1}$ and $R_+=(1-2h)^{-1}$.
For $v\in B_{hR_-}$ the disk $B_{R_-}$ lies inside $B(v,1)$,
and for $v\in B_{hR_+}$ the latter lies inside $B_{R_+}$.
The margins absorb the difference between a circle hit by a hexagon
and an exit by its center. Averaging these two comparisons gives
\[
 (1-2h)^{5/4}m_h(1)
 \le \liminf_{\eta\downarrow0}\frac{b_\eta}{a_\eta}
 \le \limsup_{\eta\downarrow0}\frac{b_\eta}{a_\eta}
 \le (1+2h)^{5/4}m_h(1).
\]
Comparison with inscribed and circumscribed squares and
\cite[Proposition~4.9, (4.28)]{GPS13} bounds the middle quantities
away from zero and infinity. Dividing the upper bound by the lower
bound and sending $h$ to zero proves the first limit. The same
proposition gives $a_{\eta/R}/a_\eta\to R^{-5/4}$. The identity
$b_\eta(R)=b_{\eta/R}$ and \eqref{eq:rate} give the other two limits.
\end{proof}

Time $\lambda$ in our convention corresponds to time
$\lambda a_\eta/b_\eta$ for the GPS clock. For the same set of
pivotal sites, replacing the mass $\eta^2/a_\eta$ by $r_\eta$ thus
multiplies the limiting measure by $k_4^{-1}$. The change in which
sites are selected by a radial cutoff is treated separately in
Proposition~\ref{prop:radial}.

\section{Removing the small updates}\label{sec:surgery}

Suppose a shortest path uses a site \(v\) that the cutoff will close.
How far must one go to rejoin the two neighbors of \(v\) on the path?
There are two distinct estimates to make. Many sites may require a short
detour. A longer detour may cost much more, but the failure to
find a short one forces four alternating arms in an intermediate
configuration. We use this extra event to count the sites at which
we have to search farther.

For a graph \(G\), let \(S_G(z;a,b)\) be the minimum number of edges of
a path from \(B(z,a)\) to \(B(z,b)^c\), with value \(+\infty\) if there
is no path. Stop at the first exit from the larger disk. Throughout
this section \(W\) is a bounded window containing the outer disk with
a fixed positive margin. Constants may depend on this window and on
the upper time bound \(\Lambda<\infty\).

\begin{proposition}[Comparison with free endpoints]\label{prop:annulus}
There are \(\kappa,\xi>0\) and \(C_W<\infty\) such that for all sufficiently
small \(\delta>0\), all sufficiently fine meshes and \(0\le\lambda\le\Lambda\),
with probability at least \(1-C_W\delta^\xi\),
\begin{equation}\label{eq:annulus}
 S_{H_n(\lambda,\delta)}(z;a+C_W\delta^\kappa,b-C_W\delta^\kappa)
 \le S_{F_n(\lambda)}(z;a,b)+ C_W\delta^\xi q_n .
\end{equation}
Here \(0<a<b\), the annulus on the left must have positive width,
and the mesh threshold may depend on \(\delta\).
\end{proposition}

The freedom to move both endpoints in \eqref{eq:annulus} will be
used in Lemma~\ref{lem:escape}. For prescribed endpoints we will use
the underlying bound on the cost of the detours, keeping the entire
path.

\subsection{One deletion and the arms forced by failure}

For one scale \(r\), pass from \(H_n(\lambda,r)\) to \(H_n(\lambda,2r)\).
The sites to be closed are precisely the initially closed sites with
\(\tau_v\le\lambda\) and \(r\le Z^0(v)<2r\).
In a bounded region to be specified, order them lexicographically
in lattice coordinates. Defer the deletions outside the region.
The initial deletion layer starts from \(F_n(\lambda)\) and requires
a minor change described below.

Write \(d=d_{\min}>1\), using the critical exponent from
\cite[Corollary~1.2]{DMMY} and the lower bound of \cite{AB}.
Choose
\begin{equation}\label{eq:trials}
 \kappa=\min\{(d-1)/4,1/16\},\qquad
 h=r^\kappa,\qquad s_i=Kr\,2^i\quad(0\le i\le J),
\end{equation}
where \(K\) is a sufficiently large absolute constant and \(J\) is
maximal with \(s_J\le\sqrt r\). In particular \(s_J>\sqrt r/2\).
At scale \(s\) we search in the lattice rhombus
\[
 Q(v,s)=\{v+\eta(i e_0+j e_1):i,j\in\Z,\ \max(|i|,|j|)\le\lceil ns\rceil\}.
\]
Equality in the coordinate bound defines its inner vertex boundary. Its diameter, even
after a fixed enlargement, is \(o(h)\) uniformly over the search scales. We take \(r\ge8\eta\).

Start with a simple crossing and process only the band
\begin{equation}\label{eq:band}
             a+2h\le |v-z|\le b-2h .
\end{equation}
If \(v\) does not lie on the current path, close it and proceed.
Otherwise let \(u,w\) be its predecessor and successor. Close \(v\).
In the resulting configuration test whether \(u,w\) are connected in
\(Q(v,s_i)\), in increasing order of \(i\). At the first success take
a simple connecting path, shorten its portions in the critical
clusters as specified below, splice it into the original path and
erase loops. An unsuccessful test leaves the path to be repaired
unchanged.

\begin{lemma}[Four arms after a failed test]\label{lem:failed}
If \(u,w\) are disconnected in \(Q(v,s)\) after deletion and their two
open components both reach its vertex boundary, then four alternating
arms run from the neighbors of \(v\) to Euclidean distance \(c_0s\)
in that configuration, for an absolute \(c_0>0\).
\end{lemma}
\begin{proof}
Take disjoint simple open paths in the two components up to their
first visits to the boundary. From each keep the portion following
its last visit to the neighbor cycle of \(v\), including that visit.
These two crossings divide the punctured rhombus into two sectors.
In either sector an open connection between the two open sides
would connect the components. By crossing duality for site percolation
on the triangular lattice, each sector contains a closed arm joining
the inner cycle to the outer boundary. The arms alternate, and a
fixed reduction of the outer radius absorbs the rounding of the
rhombus.
\end{proof}

\fig{detour}{detour}{(a) The path uses bridge $v$ in $Q(v,s)$. Panels (b) and (c)
show alternative outcomes after closing $v$. Either a blue detour
rejoins $u$ and $w$, or their disjoint components both reach the
boundary and force two separating closed arms.}

As illustrated in Figure~\ref{fig:detour}, the two components reach the boundary in the free-endpoint
construction. Follow the path in either direction before the splice.
The corresponding endpoint lies at distance at least \(2h\) from
\(v\), and neither part uses the deleted site again. In
Section~\ref{sec:endpoints} we verify the same condition even when
an endpoint is adjacent to \(v\).

\subsection{A uniform bound on the cost of a detour}

\paragraph{The critical metric in a deterministic box.}
A detour is chosen after the configuration has been observed.
We therefore bound the distance between the endpoints of every
critical open path in each of a deterministic family of boxes.
As in \cite[Section~1]{DMMY}, put
\[
 \Lambda_N=\{(i e_0+j e_1)/N:i,j\in\Z,\ 0\le i,j<N\}.
\]
The geometric unit rhombus is spanned by \(e_0,e_1\).
Its lattice approximation has left and right sides given by the
first and last columns. We write \(\partial\Lambda_N\) for the
inner vertex boundary, the sites with \(i\) or \(j\) in \(\{0,N-1\}\),
and \(D_N\) for critical graph distance in the box, measured in steps. A path \(\gamma\) has endpoints \(\gamma_-,\gamma_+\).
For any fixed \(a_*>0\) and \(A>0\), for large \(N,M\) we have
\begin{equation}\label{eq:allpaths}
 \P\left(
 \begin{array}{c}
  \exists\text{ critical open path }\gamma\subset\Lambda_N
    \text{ with }\dist(\gamma,\partial\Lambda_N)\ge a_* ,\\
  D_N(\gamma_-,\gamma_+)> C M q_N
 \end{array}\right)\le C' M^{-A}.
\end{equation}
Here \(\dist\) is Euclidean separation in the unit embedding.
Using the sides of the geometric rhombus changes it by \(O(1/N)\),
which can be absorbed by halving the fixed margin \(a_*\).

We detail the quantile convention in \eqref{eq:q}, since the
two bounds used here are first stated with different quantiles.
In \cite[Section~3.2.1]{DMMY} the conditioning event
\(\mathcal E_N\) requires three left-to-right crossings, closed,
open, closed from top to bottom. The two closed clusters are at
distance two in the underlying lattice graph. Use the side midpoints of the geometric rhombus. With
\(b_*=10^{-4}\), each of these clusters
hits its respective top or bottom side within \(b_*\) of the midpoint
and stays at least \(2b_*\) away from the other three midpoints.
The middle cluster hits both lateral sides within \(b_*\) of their
midpoints and avoids the \(2b_*\)-neighborhoods of the top and bottom
midpoints.

Every common neighbor of the two closed clusters is open, since
otherwise they would merge. Joining this neighbor to the top and
bottom sides through the two clusters gives a top-to-bottom path
on which it is the only open site. By planarity every open
left-to-right crossing passes through all the common neighbors.
Conversely, if closing a site destroys all open left-to-right
crossings, duality gives a simple closed top-to-bottom crossing
through it. This crossing must meet both original closed crossing
clusters. The portions on either side of the changed site must meet
different clusters, since the clusters were distinct. Thus the site
is a common neighbor.

The order of these neighbors is the same on any simple open crossing oriented from
left to right. Indeed, if one crossing visited \(x\) before \(y\) and
another visited \(y\) before \(x\), the first crossing up to \(x\)
followed by the second from \(x\) onward would avoid \(y\).
Erasing loops would give a crossing missing a required site.

Thus the first and last common neighbors in this order are well
defined, even when they coincide. This is the pivotal order used in
\cite[Sections~3.2.1 and~3.2.3]{DMMY}. Write \(X_N\) for their
in-box distance under the conditional law and \(q_N(t)\) for its
\((1-t)\)-quantile, so \(q_N=q_N(\mathfrak p)\).

For any \(\nu>0\), \cite[Proposition~7.1, (7.2)]{DMMY} bounds the
distance for all paths simultaneously by
\[
 C q_N(p_*)\bigl(M+\dist(\gamma,\partial\Lambda_N)^{-1/4-\nu}\bigr)
\]
outside an event of probability at most \(C'M^{-A}\), with a fixed
\(p_*=p_*(\nu)>0\). To compare the quantiles, use
\cite[Proposition~3.11 and Lemma~5.1]{DMMY}.
We have \(\P(\mathcal E_N)\ge c_*>0\) for large \(N\).
For any \(\gamma_0>0\), outside an event of probability at most
\(\gamma_0\), simultaneously for connected pairs in the box,
\[
 D_N(x,y)\le C_{\gamma_0}q_N\,d_{\rm path}(x,y)^{1/4}.
\]
Here \(d_{\rm path}\) is the infimum of the Euclidean diameters of
connecting open paths in the box, hence is bounded by the diameter
of the box. Taking \(\gamma_0<c_*p_*\) and conditioning on
\(\mathcal E_N\) proves \(q_N(p_*)\le Cq_N\). This gives
\eqref{eq:allpaths}. For the finitely many \(N\) below a sufficiently
large fixed threshold, set the auxiliary \(q_N=1\) and use the
deterministic bound \(N^2\) on a simple path.

For comparison across scales we use two consequences of the critical
metric estimates, as detailed in Appendix~\ref{app:scale}.
We have \(q_{2j}/q_j\to 2^d\) and \(q_k\asymp q_m\) uniformly for
\(m\le k\le 2m\). Thus for every \(\theta>0\),
\begin{equation}\label{eq:dyad}
 c_\theta(m/n)^{d+\theta}\le q_m/q_n
              \le C_\theta(m/n)^{d-\theta}\qquad(1\le m\le n).
\end{equation}
Indeed, telescope the ratios along powers of two between the
two dyadic intervals. Each sufficiently late ratio lies between
\(2^{d-\theta}\) and \(2^{d+\theta}\), and the finitely many earlier
ones only change the constants.

For the geometry in Figure~\ref{fig:annuli}(a), at a trial scale
\(s\) tile the lattice by half-open coordinate
boxes with \(m=\lceil ns\rceil\) rows and columns. For each box
take the \(3\)-by-\(3\) array about it as the inner box and the
\(7\)-by-\(7\) array as the outer box. The former contains every
\(Q(v,s)\) for \(v\) in the central box. The latter is a copy of
\(\Lambda_{7m}\), in which the former stays a fixed positive fraction
of the side length away from the boundary.
Since \(7m\le n\) for small \(r\) and \(m/n\asymp s\),
\((1+q_{7m})/q_n\le C_\theta s^{d-\theta}\).
Apply \eqref{eq:allpaths} with \(M=r^{-\theta}\) and \(A\theta>4\).
Over all scales at this layer there are at most
\(C_W r^{-2}(1+\log(1/r))\) outer boxes needed for centers in \(W\).
Except with probability \(C_W r\), every critical open segment
in an inner box can be replaced in its outer box by a critical open
path of at most \(C_\theta q_n r^{-\theta}s^{d-\theta}\) steps.

\fig{annuli}{annuli}{(a) Each cell has $m=\lceil ns\rceil$ rows and columns. As $v$ moves
in the dark cell, $Q(v,s)$ stays in the $3m$ inner box. Critical paths
are shortened in the $7m$ outer box. (b) The closest pair has separation
of order $x$. The third site is at distance of order $y$ from the pair.
Each shaded annulus supplies a separate four-arm test. Radial scales
are compressed.}

\paragraph{The number of updates in a search region.}
We use quasi-multiplicativity and the four-arm exponent
\cite[(2.6)--(2.7)]{vdBN}, \cite[Theorem~4]{SW},
\cite[Lemma~2.2]{DMMY}. For \(\eta\le x\le y\le t\le1\),
\begin{equation}\label{eq:fourpower}
\begin{aligned}
 \alpha_4(x,t)&\asymp\alpha_4(x,y)\alpha_4(y,t),\\
 c_\theta(x/y)^{5/4+\theta}&\le\alpha_4(x,y)
                     \le C_\theta(x/y)^{5/4-\theta}.
\end{aligned}
\end{equation}
At the mesh scale the arms start from neighbors of the central
site. Rounding, or changing a radius by a bounded factor, affects
only the constants. In particular, \(x^2/\alpha_4(x,1)\le
C_\theta x^{3/4-\theta}\).

\begin{lemma}[Local counts and separation]\label{lem:arms}
Let \(J_r(Q)=\#(\cM_n(\Lambda,r)\cap Q)\), counting marks of both
initial colors, and let \((j)_k=j(j-1)\cdots(j-k+1)\).
For \(\eta\le r\le 1\), any box \(Q\) of side at most a fixed multiple of \(r\),
\(0<\theta<3/4\) and \(k=1,2,3\),
\begin{equation}\label{eq:fac}
              \E (J_r(Q))_k \le C_\theta r^{k(3/4-\theta)}.
\end{equation}
At a fixed cutoff \(r\le1\), the expected number of distinct
ordered pairs of marks in \(W\) at distance at most \(t\le r\)
is bounded by \(C_{W,r,\theta}t^{3/4-\theta}\), uniformly in the mesh.
\end{lemma}
\begin{proof}
A clock rings with probability at most \(\Lambda r_\eta\),
independently of the critical field. For \(k=1\) the bound is
\(C(r/\eta)^2 r_\eta\alpha_4(\eta,r)\le Cr^2/\alpha_4(r,1)\).

In the pair and triple counts we group separations of at least
\(r\) into a final class of scale \(r\). Since \(\diam Q=O(r)\),
this affects only constants. We omit an annular test if the outer
radius is no larger than the inner radius.
For a pair at dyadic separation scale \(x\), read four arms about
each to radius \(cx\), and around the pair from \(Cx\) to order
\(r\). The annuli are disjoint. The joint arm probability is at most
\(C\alpha_4(\eta,r)\alpha_4(\eta,x)\) by \eqref{eq:fourpower}.
If the first site ranges in \(Q\), the number of choices is at most
\(C(rx/\eta^2)^2\). Including the two clock factors, the contribution
is bounded by
\[
 C\,\frac{r^2}{\alpha_4(r,1)}\,\frac{x^2}{\alpha_4(x,1)}.
\]
Summing over dyadic \(x\) gives the second moment estimate in
\eqref{eq:fac}. For the separation assertion use \(C_W\eta^{-2}\)
choices for the first site and sum only up to \(t\).

For a triple, as in Figure~\ref{fig:annuli}(b), let \(x\) be the dyadic scale of the closest pair and
\(y\) that of the distance from the third site to this pair. There
are at most \(C(rxy/\eta^3)^2\) choices. Read four arms from each
member of the pair to \(cx\), around the pair from \(Cx\) to \(cy\),
about the third site to \(cy\), and around the triple from \(Cy\)
to order \(r\). Choosing \(c\) small and \(C\) large makes all
these annuli disjoint. Omit ranges of bounded aspect ratio, which
cost only a constant by quasi-multiplicativity. The joint arm
probability is bounded by
\[
 C\alpha_4(\eta,r)\alpha_4(\eta,x)\alpha_4(\eta,y).
\]
After multiplying by the number of choices and the three clock
factors, the bound becomes
\[
 C\,\frac{r^2}{\alpha_4(r,1)}\,\frac{x^2}{\alpha_4(x,1)}
                      \,\frac{y^2}{\alpha_4(y,1)} .
\]
The sums over \(\eta\lesssim x\lesssim y\lesssim r\) are geometric.
\end{proof}

Cover the buffered window by \(O_W(r^{-2})\) boxes of side comparable
to \(r\). By \eqref{eq:fac} and \(\ind_{\{j\ge3\}}\le(j)_3/6\),
the probability that some box contains at least three marks is at most
\(C_W r^{1/4-3\theta}\). To count occupied boxes inside a given outer
box of side \(O(s)\), color the small boxes periodically so the
\(O(r)\)-neighborhoods determining occupancy are disjoint within
each color. For a fixed color the occupancy indicators are
independent and their sum has mean at most
\(m_{r,s}=C_\theta s^2 r^{-5/4-\theta}\). Bernstein's inequality bounds
this sum by a sufficiently large multiple of
\(m_{r,s}+\log(1/r)\), except with probability at most \(r^5\).
Take the union over colors and outer boxes, and only then intersect
with the event of at most two marks per small box. This order avoids
conditioning the independent indicators. The resulting bound in
every search region is
\[
             C_\theta\bigl[\log(1/r)+s^2r^{-5/4-\theta}\bigr]
\]
marks, with failure probability at most
\(C_W(r+r^{1/4-3\theta})\).

A simple replacement path visiting \(j\) newly opened sites consists
of at most \(j+1\) critical open segments and at most \(2j\) edges
incident to new sites. Keep the latter edges, including edges between
two adjacent new sites. Shorten each critical segment in the
corresponding outer box. These shortened portions survive every
subsequent deletion. The entire replacement, in units of \(q_n\),
costs at most
\begin{equation}\label{eq:single}
 K_r(s)=C_\theta r^{-\theta}s^{d-\theta}
        \bigl[\log(1/r)+s^2r^{-5/4-\theta}\bigr].
\end{equation}
This also bounds the net increase after splicing and loop erasure.

\subsection{How many detours are needed?}

\paragraph{Sites on a simple path.}
Let \(N_{\rm cand}\) count the sites in \(W\) with \(\tau_v\le\Lambda\),
\(Z^0(v)\ge r\), and two vertex-disjoint open arms in \(F_n(\Lambda)\)
across the annulus centered at \(v\) of radii \(Cr,ch\). Take \(C\)
large and \(c\) small so that this annulus is disjoint from the
region used to check \(r\)-importance and lies well inside distance
\(h\). At a processed site on a simple crossing, the portions
before and after the site yield these two arms by \eqref{eq:band}.
The count includes all candidates, whether or not the path uses them.

The outer event has probability at most
\(C_\theta(r/h)^{1/4-\theta}\). Indeed, for fixed \(\Lambda>0\)
the GPS time \(\Lambda a_\eta/b_\eta\) tends to \(\Lambda/k_4>0\).
Bound it between two fixed positive times. By monotonicity of crossing
probabilities, \cite[(10.7)]{GPS18} at these two times and comparability
of the length conventions give \(\eta L(p_n(\Lambda))\asymp1\).
For \(\Lambda=0\) the graph is already critical.
Thus the two-open-arm estimate at criticality applies up to a constant
by \cite[(2.8)--(2.9)]{vdBN} and \cite[Section~6]{Nolin}.
At criticality this probability is bounded by a constant times the
alternating two-arm probability, whose exponent is \(1/4\)
\cite{SW}. The center clock, the inner critical arms and the outer
open arms use independent data. Consequently
\begin{equation}\label{eq:ordinary}
 \E N_{\rm cand}\le
 C_\theta r^{-5/4-\theta}(r/h)^{1/4-\theta}
       \le C_\theta r^{-1-\kappa/4-2\theta}.
\end{equation}
The gain from the outer two arms is essential here. Counting all
\(r\)-important marks would give an exponent \(5/4\) where the
argument needs an exponent close to one.

\paragraph{Sites where the search must be enlarged.}
The current configuration depends on the entire deletion history.
Enlarge the set of admissible configurations by setting
\[
 X=\{x:\tau_x\le\Lambda\},\qquad
 Z^X(v)=\sup_{\omega:\,\omega|_{X^c}=\omega^0|_{X^c}} Z^\omega(v),
\]
where \(Z^\omega\) is the four-arm radius in \(\omega\).
To test \(Z^X(v)\ge R\), it suffices to try all assignments on the finite
set \((X\cap B(v,R+2\eta))\setminus\{v\}\), since the arms avoid
their center and stop on first exit.
This includes all intermediate configurations, even if the order
of the deletions depends on the sample. The set \(X\) includes rings
at initially open sites and is independent of \(\omega^0\).

We use the stability estimate of Garban, Pete and Schramm
\cite[Lemma~8.5]{GPS18} for the independent update set. See also
the near-critical extension in \cite[Lemma~3.7]{Yao26}. In the GPS
convention, for a fixed site \(v\) and scales satisfying
\(2\eta<e\) and \(16e<R\le1\),
\begin{equation}\label{eq:importance}
 \P\bigl(Z^X(v)\ge R,\ Z^0(v)\le e\bigr)
 \le C_\Lambda\,\frac{e^2\alpha_4(\eta,e)}{\alpha_4(R,1)} .
\end{equation}
To use this estimate, couple the exponential clocks by the same
unit-rate variables. By Lemma~\ref{lem:rate} a fixed terminal time
in the convention of \cite{GPS18} suffices to include \(X\) for all
fine meshes. Enlarging \(X\) can only increase \(Z^X\).
The events up to radius \(R\) are local, so they may be read in
the interior of a sufficiently large domain. To accommodate the
choice of norm and the rounding of radii take \(e=C'r\), \(R=c's\),
with \(C'\) large and \(c'\) small. Choose \(K\) in \eqref{eq:trials}
so that \(c'K>16C'\).

Let \(N_s\) count sites in \(W\) with \(\tau_v\le\Lambda\),
\(Z^0(v)<2r\) and \(Z^X(v)\ge c_0s\). A failed test at \(s\)
places its center in this list by Lemma~\ref{lem:failed}.
The two arm-radius conditions are determined without reading the
clock at \(v\), since all arms avoid their center. Thus we may
multiply the fixed-site bound \eqref{eq:importance} by the ring
probability as well as the number of sites. Using
\eqref{eq:fourpower} gives
\begin{equation}\label{eq:failedcount}
\begin{aligned}
 \E N_s
 &\le C_W\eta^{-2}\Lambda r_\eta\,
             \frac{r^2\alpha_4(\eta,r)}{\alpha_4(s,1)}\\
 &\le \frac{C_W r^2}{\alpha_4(r,1)\alpha_4(s,1)}
 \le C_{W,\theta}r^{3/4-\theta}s^{-5/4-\theta}.
\end{aligned}
\end{equation}
In particular \(\P(N_{s_J}\ge1)\le C_{W,\theta}r^{1/8-2\theta}\).
Outside this event every required search succeeds by its last scale.

\paragraph{Adding the costs.}
On the events just constructed, the increase in length up to
\emph{any prefix} of this layer of deletions is at most \(q_nU_r\),
where
\begin{equation}\label{eq:budget}
 U_r=K_r(s_0)N_{\rm cand}+\sum_{i=0}^{J-1}K_r(2s_i)N_{s_i}.
\end{equation}
Indeed, charge each site once, at the first successful scale.
For instance, a detour found on the third trial costs at most
\(K_r(4s_0)\), and its center is counted by \(N_{2s_0}\).
A success at \(2s_i\) has a preceding failure at \(s_i\). The
unsuccessful searches add no length, and a closed site cannot return
to a later path. A site may be counted at several scales on the right of \eqref{eq:budget}.
The entire budget \(U_r\) depends only on the sample, so the bound holds for
every path with the stated arm properties, without a union bound
over paths.

Set \(\ell_r=\log(1/r)\). Multiplying \eqref{eq:single} by
\eqref{eq:ordinary} and \eqref{eq:failedcount}, respectively, gives
\begin{align*}
 K_r(s_0)\E N_{\rm cand}
 &\le C \ell_r r^{d-1-\kappa/4-4\theta},\\
 K_r(2s)\E N_s
 &\le C\left(\ell_r r^{3/4-2\theta}s^{d-5/4-2\theta}
        +r^{-1/2-3\theta}s^{d+3/4-2\theta}\right).
\end{align*}
The exponents can be checked before the small losses in \(\theta\).
The first line saves \(d-1-\kappa/4\ge15(d-1)/16\).
For the first term in the second line use \(Kr\le s\le1\)
to save \(\min\{3/4,d-1/2\}\). The last term uses \(s\le\sqrt r\)
and saves \(d/2-1/8\). All three powers are positive. The distinction between the
two counts is what makes this possible. Using \(N_{\rm cand}\)
also for the largest detours would lose the factor coming from
the failed search at the preceding scale.
For definiteness take
\[
 u_*=\min\{d-1,1/8\},\qquad \theta=u_*/256,\qquad \xi=u_*/64.
\]
Using \(s^{-2\theta}\le r^{-2\theta}\) and
\(\ell_r^2\le C_\theta r^{-\theta}\) to cover the \(O(\ell_r)\) scales
gives \(\E U_r\le C_Wr^{2\xi}\). Markov's inequality and the
exceptional probabilities above show that with probability at least
\(1-C_Wr^\xi\) the construction succeeds and adds at most
\(q_nr^\xi\) steps throughout the layer.

\begin{proof}[Proof of Proposition~\ref{prop:annulus}]
Begin with a shortest crossing if one exists. Having processed the
band \eqref{eq:band}, keep the portion of the repaired path ending
at its first exit from \(B(z,b-4h)\) and starting at its last
preceding visit to \(B(z,a+4h)\). Every interior vertex of this
portion is between the new radii. Each endpoint can overshoot by at
most one mesh step. Since \(4h-\eta>2h\), the entire portion
lies in the processed band.
We may now close every deferred site and obtain a crossing in
\(H_n(\lambda,2r)\).

Choose \(r_0=2^{-k}\delta\in[8\eta,16\eta)\), taking \(n\) large
enough that \(k\ge1\). At the first layer pass directly from
\(F_n(\lambda)\) to \(H_n(\lambda,2r_0)\). Drop the lower condition
\(Z^0\ge r_0\) in the counts \(J_{r_0}\) and \(N_{\rm cand}\).
There are only boundedly many sites per \(r_0\)-box, so the
\(j\)-th factorial moment of the number of rings there is at most
\(C r_\eta^j\), sufficient for \eqref{eq:fac} since \(r_0\asymp\eta\).
Also \(\alpha_4(\eta,r_0)\asymp1\), so \eqref{eq:ordinary} holds.
Every deleted site still satisfies \(Z^0<2r_0\), as required in
\eqref{eq:failedcount}.

Successive layers use \(r_j=2^jr_0\), \(0\le j<k\), starting each
time with the two radii left by the previous layer. At each end
the total loss in radius is at most \(4\sum_{j<k}r_j^\kappa\).
The normalized additional length and the total failure probability
are bounded by \(C_W\sum_{j<k}r_j^\xi\). For every \(t>0\),
\(\sum_{j<k}r_j^t\le\delta^t/(2^t-1)\). Choose \(C_W\) large enough to absorb both sums, in particular
\(C_W\ge4/(2^\kappa-1)\). The positive width assumed in the
proposition then guarantees positive width at every stage. Increasing
the inner radius or decreasing the outer radius can only lower the
minimum crossing cost. This proves \eqref{eq:annulus}.
\end{proof}

Even a window containing no mark at a fixed cutoff may contain many
newly opened sites in the full configuration. In a fixed rectangle
of positive area, at fixed \(\lambda>0\), their expected number is
of order \(1/\alpha_4(\eta,1)\), which diverges. Thus in the
fast-crossing argument below, the absence of cutoff marks identifies
the \emph{repaired} crossing as a critical one. The original crossing
may still use many smaller updates.

\section{Comparison at common endpoints}\label{sec:reference}

The annulus comparison allows a small loss at each end of the crossing.
For Theorem~\ref{thm:cutoff} we must keep both endpoints, even if the
first site to be deleted is a neighbor of one of them. Write
$D_{\rm r}=D_{H_{\rm r}}$. For all sufficiently large $n$ we have
$\eps_n\le\delta_0$, so $H_{\rm r}\subseteq H\subseteq F$.
Once the reference cluster is constructed, it follows that
\[
 D_F(a,b)\le D_H(a,b)\le D_{\rm r}(a,b)<\infty,\qquad a,b\in\cA_n.
\]
We first bound the right-hand side and then show that every path within
this length bound stays in a large deterministic window with high
probability. This will allow us to use a single set of local estimates
throughout the deletion procedure.

\subsection{The reference cluster and short open circuits}

\begin{lemma}[Reference estimates]\label{lem:reference}
Fix $\lambda_{\rm r}>0$ and then a sufficiently small $\delta_0>0$.
For all $n\ge n_0$, the graph $H_{\rm r}$ almost surely has a unique
infinite cluster. There are $c,C>0$ such that, uniformly in $x\in\R^2$
and $n\ge n_0$,
\[
 \P\big(|a_n(x)-x|>s\big)\le Ce^{-cs},\qquad s\ge1.
\]
For each $M<\infty$,
\begin{equation}\label{eq:moment}
 \sup_{\substack{n\ge n_0\\ |x-y|\le M}}
 \E\left[\left(\frac{D_{\rm r}(a_n(x),a_n(y))}{q_n}\right)^{5/4}\right]
 <\infty .
\end{equation}
There are constants $A_0,C_0<\infty$ with the following properties,
uniformly in the center $z$, $R\ge1$ and $n\ge n_0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
 \item Except on an event of probability at most $Ce^{-cR}$, the
 reference infinite cluster contains a closed walk of open sites in
 $B(z,C_0R)\setminus B(z,R)$ of length at most $A_0Rq_n$.
 The walk visits a reference mark and contains a simple circuit
 surrounding $B(z,R)$. The circuit itself need not visit the mark.
 \item With probability tending to one as $R\to\infty$, there is such
 a circuit together with a reference path from $a_n(z)$ to the circuit,
 both in $B(z,C_0R)$, of combined length at most $A_0Rq_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A representative for each block.}
Let $k$ be a block size to be chosen below. Tile the plane by
rectangular blocks with horizontal and vertical periods
\[
 h_n=\frac{\lfloor kn\rfloor}{n},\qquad
 v_n=\frac{\sqrt{3}\lfloor kn/\sqrt{3}\rfloor}{n}.
\]
These are lattice periods in the indicated directions, both equal to
$k+O(\eta)$. The block centers form a copy of $\Z^2$.
In a thin horizontal strip through the middle of a block, extending
across its full width, require a left--right crossing in $H_{\rm r}$
and the absence of such a crossing in $\omega^0$. A chosen reference
crossing then contains a bridge. Use one of these bridges as the
representative of the block, with deterministic choices made in
lattice order. All edges incident to the block use this same
representative.

For horizontally adjacent blocks require a vertical reference crossing
in each block and a horizontal one in their union. These connect
the two strip crossings, as in Figure~\ref{fig:circuit}(a). For vertically adjacent blocks a vertical
crossing of the union suffices. Here a crossing is realized by a curve
inside the rectangle covered by a chain of open hexagons, each meeting
the curve. At an intersection of transverse curves, the two covering hexagons are equal
or adjacent, since only three hexagons meet at any vertex. Thus the
corresponding lattice paths join with at most one extra step, and
their centers stay within $\eta$ of the rectangles.

\fig{circuit}{circuit}{(a) The thick segments join $r_1$ to $r_2$ via the two vertical
crossings and a crossing of the double block. (b) The boundary stations lie on
the dashed square. The green walk surrounds $B(z,R)$, and the blue
path joins the central representative to the walk. Diamonds indicate
selected representatives.}

\emph{Good edges.}
Call a coarse edge good if these requirements hold for its two
blocks and their representatives can be connected by at most $Kq_n$
reference steps in a fixed enlargement of the double block. We can
make the probability of a good edge arbitrarily close to one while
keeping the dependence range bounded by an absolute constant in
coarse units. Here are the choices in order.

First make the strip aspect ratio large. A long critical crossing must
avoid a closed transverse crossing in each of many disjoint subrectangles
of bounded aspect ratio. By RSW and independence its probability is
small. Next take $k$ so large that even the strip width is much larger
than the correlation length in the full graph at time $\lambda_{\rm r}$.
As in the proof of \eqref{eq:ordinary}, comparison with two fixed
GPS times gives $\eta L(p_n(\lambda_{\rm r}))\asymp1$.
Failure of a required crossing entails a transverse crossing by
closed sites. These sites have subcritical density. By the uniform
exponential decay estimate in \cite[Lemma~39, (7.19)]{Nolin}, their crossing
probability tends to zero as the width in correlation lengths grows.
Here one passes from lattice rhombi to a fixed rectangle by covering it
by a bounded number of smaller rhombi. A transverse path crosses the
annulus between one of them and its concentric double, forcing an
easy-direction crossing in one of four strips. For these strips the required exponential bound is
\cite[Remark~40, (7.23)]{Nolin}, applied to the subcritical
density $1-p_n(\lambda_{\rm r})$. Thus all required full crossings can
be made highly probable.

To pass to the cutoff, first strengthen each required crossing by
extending its rectangle by $3u$ in both longitudinal directions and
narrowing it by $3u$ on each transverse side. Take $0<u<1$ small
compared with the strip width. Use these fixed rectangles at the limiting
block size $k$. A path in the $u$-neighborhood of a strengthened
rectangle that comes within $u$ of both target sides yields a crossing
of the original rectangle, by trimming at the two sides. This remains
true after the $O(\eta)$ rounding of the blocks. For the upper bound on
the critical crossing probability use the opposite adjustment.

By \cite[Proposition~8.6]{GPS18}, the probability of a full crossing
of one of the strengthened rectangles without such a $u$-approximate
reference crossing is at most
\[
 C(k,u,\lambda_{\rm r})\,\frac{\delta_0^2}{\alpha_4(\delta_0,1)}.
\]
Indeed the two configurations differ from the critical one only at
sites whose clocks ring before a fixed time in the normalization of
\cite{GPS18}, by Lemma~\ref{lem:rate}. They agree at all sites with
initial importance at least $C'\delta_0$ in the convention of that
paper, for a fixed $C'$ accounting for the choice of norm. Take
$2\eta<C'\delta_0<u/32$ and apply the proposition in a fixed domain
containing the rectangles and their buffers. Thus we may choose
$\delta_0$ small after $k,u$ have been fixed, and then take $n$ large.

For this fixed cutoff the number of marks in the enlarged double
block is tight by Lemma~\ref{lem:arms}. Erase loops in a connecting
path and split it at its bridges. Each remaining critical segment
lies in a lattice rhombus with $N\asymp kn$ rows, at a fixed
fraction of its side length from the boundary. Choose the enlargement
in the definition of a good edge to contain this rhombus.
Equation~\eqref{eq:allpaths} then shortens all segments simultaneously
within the enlargement. For $N\ge n$ the lower bound in
\eqref{eq:dyad} applied to $q_n/q_N$ gives
$q_N/q_n\le c_\theta^{-1}(N/n)^{d+\theta}$, which is bounded for fixed $k$.
Choosing $K$ large now gives the asserted probability. The test for
goodness itself uses only sites and clocks in a fixed multiple of
the blocks, allowing a collar of width $\delta_0+O(\eta)$ for
importance. Translations by the block periods reduce the estimates
to two edge orientations.

\emph{A circuit made of short connections.}
By the domination theorem of Liggett, Schonmann and Stacey \cite{LSS},
we can couple the good edges to independent bond percolation on
$\Z^2$ of fixed density $\pi_*$ as close to one as desired, with each
open bond good. To retain the original states, clocks and priorities,
sample them conditionally on the good-edge field in this coupling.
Only events about the original graph will be carried back to its law.
Write $\mathcal I$ for the infinite bond cluster.
Replacing its edges by the chosen paths connects all its
representatives in one infinite component of $H_{\rm r}$.

The distance in coarse units from any location to $\mathcal I$ has an
exponential tail. Indeed, if a disk of radius $l$ misses $\mathcal I$,
so does an inscribed lattice square of side comparable to $l$.
The union of the finite open clusters meeting that square is a finite
connected vertex set in the underlying grid. Its edge boundary is
closed and contains, in the dual, a circuit enclosing the square.
There are at most $Cm^2 3^m$ possible simple circuits of length $m$
surrounding the center. Sum over $m\ge cl$ using $3(1-\pi_*)<1$.

As in Figure~\ref{fig:circuit}(b), place stations on the boundary of
the square centered at $z$ with side
$6R$, and on the segment from $z$ to one corner. Include the corners and
$z$, with consecutive spacings in $[\rho R/2,\rho R]$ for a fixed
small $\rho>0$. Project every station to a nearest vertex of $\mathcal I$
in the physical plane, breaking ties in lexicographic order. Except with
probability $Ce^{-c\rho R/k}$, all projections are within $\rho R/20$
of their stations. Each corresponding representative lies a further
$O(k)$ away.

Set $t=\rho R/k$. For two consecutive stations any pair of coarse
vertices in the two projection disks has $\ell^1$ distance between
$ct$ and $Ct$ in the grid. The Antal--Pisztora estimate
\cite[Theorem~1.1]{AP} bounds by $Ce^{-ct}$ the probability that
a given pair is connected but requires more than $Ct$ open bonds.
Take a union bound over the $O((1+t)^4)$ deterministic pairs
\emph{before} selecting the two projections. Since the projections
are connected, except with exponentially small probability every
consecutive pair joins in at most $Ct$ bonds. Each lifted path stays
within $C\rho R+O(k)$ of its initial station and has at most $CKtq_n$
steps. Take $\rho$ small and then $R$ large so the first bound is
less than $R/3$.

The concatenation along the boundary is a closed lattice walk through
the boundary representatives. It has winding number one about $z$
when traversed counterclockwise. To see this, slide each representative
back to its station and straighten each segment inside its station disk.
The two segments incident to a representative use the same motion of
that endpoint. Throughout this deformation the walk avoids $B(z,R)$.
Splitting the walk at repeated vertices gives simple cycles and
backtracks. Some cycle has nonzero winding number and hence surrounds
the entire disk. The total number of coarse bonds, including the
central segment, is $O(R/k)$. Following this segment and, if needed,
part of the closed walk connects the central representative to the
cycle. The length is $O(Rq_n)$ and the construction stays in
$B(z,C_0R)$ for a fixed $C_0$.

On dyadic radii the failure probabilities are summable. Almost surely
the component of the representatives thus has arbitrarily large
surrounding circuits about the origin. Every infinite component must
meet one of them, by planarity. This proves uniqueness, and the same
circuits give uniqueness in any of the larger graphs considered here.
The representative of the projection of $x$ belongs to $\cA_n$.
The priority term $U_v$ can add at most one to the distance to this
candidate, proving the asserted displacement tail.

\emph{Access from an arbitrary anchor.}
For a fixed center $z$ and $s\ge1$, let
$J_s^{\rm r}=\#(\cM_{\rm r}\cap B(z,s))$ count all reference marks,
including those outside the infinite cluster. Choose a lattice rhombus $Q_s$
of side comparable to $s$ containing the concentric disk of radius
$2s$. Let $M_s$ be the maximum, over pairs connected by a critical
open path in $B(z,s)$, of their critical distances in $Q_s$,
with empty maximum zero. The extra space out to radius $2s$ gives
a fixed relative margin in $Q_s$. Every pair connected in $B(z,s)$
by a reference path can be joined in $Q_s$ at normalized cost at most
\begin{equation}\label{eq:localV}
 V_s=\frac{(J_s^{\rm r}+1)M_s+2J_s^{\rm r}+2}{q_n},
 \qquad \|V_s\|_{3/2}\le C(1+s)^{b_2}
\end{equation}
for some $b_2<\infty$. Indeed, a simple path has at most $J_s^{\rm r}$
bridges. Shorten the intervening critical segments in $Q_s$ and
retain all incident edges. For the moment bound, covering by boxes of side $\delta_0$ and using Lemma~\ref{lem:arms} gives
$\|J_s^{\rm r}\|_2\le C(1+s)^2$. Integrating the arbitrarily high polynomial
tail in \eqref{eq:allpaths} with a fixed boundary margin and using
\eqref{eq:dyad} gives $\|M_s/q_n\|_6\le C(1+s)^{b_1}$ for some
$b_1<\infty$. Now apply H\"older's inequality with
$1/2+1/6=2/3$. In particular, the estimate holds for endpoints
chosen after seeing the configuration.

For $|x-y|\le M$ and dyadic $s>2M+2$, let $G_s$ be the event that both
anchors are in $B(x,s)$ and the circuit of part~(i) exists at scale $s$
about $x$. Then $\P(G_s^c)\le C_M e^{-cs}$. Follow an infinite reference
path from each anchor up to its first hit of the circuit and connect the
hits along the circuit. This joins the anchors in $B(x,C_0s)$.
Apply \eqref{eq:localV} at the first successful scale. Apart from
the initial scale the contribution to the moment in \eqref{eq:moment}
is bounded at scale $s$ by
\[
 \E\big[V_{C_0s}^{5/4}\ind_{G_{s/2}^c}\big]
 \le \|V_{C_0s}\|_{3/2}^{5/4}\,\P(G_{s/2}^c)^{1/6}.
\]
This is summable. The same argument applies to the anchor at $z$ and
the representative of its nearest coarse infinite-cluster vertex, since
both have exponential displacement tails. Thus they can be joined with
both the radius of the connecting path and its normalized length
uniformly tight. Use this same representative as the central one in the
station construction. With probability tending to one the extra path
has radius at most $R$ and length at most $Rq_n$. Enlarging $A_0,C_0$
gives part~(ii).
\end{proof}

\subsection{A lower bound on the cost of leaving a large window}

The reference estimate supplies competing paths. To localize the shortest
path in the full graph, we need a lower bound valid even when the path
chooses its exit point. This is where we use the free endpoints in
Proposition~\ref{prop:annulus}.

\begin{lemma}[Fast escape]\label{lem:escape}
There exist $\lambda_0,b_0,c,C>0$ such that for all sufficiently large
$n$, $0\le\lambda\le\lambda_0$, $L\ge1$ and any deterministic unit square,
the probability of an $F_n(\lambda)$-path starting in the square with
endpoint displacement at least $L$ and fewer than $b_0 Lq_n$ steps is
at most $Ce^{-cL}$.

More generally, given $\Lambda<\infty$, take $s>0$ sufficiently small
and $m=\lfloor sn\rfloor$. For $n$ large enough depending on $s$,
$0\le\lambda\le\Lambda$, $t\ge s$ and $A>0$,
\begin{equation}\label{eq:rescaled}
 \P\left(
 \begin{array}{c}
 \exists\,\gamma\subset F_n(\lambda),\ \gamma_-\in B_A,\ 
 |\gamma_+-\gamma_-|\ge t,\\
 |\gamma|< b_0(t/s)q_m
 \end{array}
 \right)
 \le C(1+A/s)^2 e^{-ct/s},
\end{equation}
where $|\gamma|$ counts steps and $\gamma_\pm$ denote the endpoints.
In particular, for any fixed $A,B<\infty$, the probability that a path
from $B_A$ of at most $Bq_n$ steps leaves $B_R$ tends to zero as
$R\to\infty$, uniformly over fine meshes and $0\le\lambda\le\Lambda$.
\end{lemma}

\begin{proof}
\emph{Critical crossings of positive width.}
For a fixed bounded window $W$,
\begin{equation}\label{eq:criticalfast}
 \lim_{b\downarrow0}\limsup_{n\to\infty}
 \P\left(
 \begin{array}{c}
 \exists\,\text{critical open path }\gamma,\ \gamma_-\in W,\\
 |\gamma_+-\gamma_-|\ge 1/2,\quad |\gamma|\le 2bq_n
 \end{array}\right)=0.
\end{equation}
Stop the path at its first displacement of at least $1/2$. Fix a
half-open lattice rhombus $Q$ of integer side $R$ with a corner
in $\T$ containing
the unit neighborhood of $W$. The stopped path lies in a cluster in
$Q$ of Euclidean diameter at least $1/2$. The number of such clusters
of either color is tight. Indeed, cover $Q$ by finitely many disks of
radius $1/32$. Each such cluster meeting one disk crosses from that disk
to outside the concentric disk of radius $1/8$. If $2k$ clusters meet
the disk, $k$ have the same color and give disjoint arms. For each color, RSW and the van den Berg--Kesten (BK) inequality
for disjoint occurrence bound this probability by $\varrho^k$ for
some $\varrho<1$. Here we use the whole-plane arm event even near the
boundary of $Q$. Summing over colors gives the bound $2\varrho^k$.

Thus, up to probability $\zeta>0$, it suffices to inspect the first
$J=J(Q,\zeta)$ clusters ranked by Euclidean diameter. Each fixed rank
converges in distribution with its normalized graph metric and planar
projection by \cite[Theorem~1.1]{DMMY}. To return to $Q$, multiply the
limiting metric by $R^d$ and the projection by $R$, translating the
latter to $Q$. Indeed $q_{Rn}/q_n\to R^d$ by \eqref{eq:fixedratio}.
In the $i$th limiting
compact metric space let $m_i$ be the minimum distance between points
whose projections are at least $1/2$ apart, with empty minimum $+\infty$.
The projection is continuous, so the set of such pairs is compact and
disjoint from the diagonal. In particular $m_i>0$ almost surely.
Existence of a pair satisfying the two weak inequalities on displacement
and distance is a closed condition in the topology with projections.
Indeed, match the witnessing points to the limit through correspondences
of vanishing distortion and projection error and use compactness.
The closed-set bound, applied separately to each rank, gives an upper
limit of at most $\zeta+\sum_{i=1}^J\P(m_i\le2b)$. Send $b$ to zero,
then $\zeta$ to zero, to obtain \eqref{eq:criticalfast}. This argument
is uniform over translates of $W$ by moving a nearest lattice point to
the origin and enlarging the fixed window slightly.

\emph{Transfer to small positive times.}
Call a center fast if the full graph has a crossing from $B(z,1)$
to the complement of $B(z,2)$ in fewer than $bq_n$ steps. Given any
target probability $p_{\rm f}>0$, choose $b$ first to make the
probability in \eqref{eq:criticalfast} less than $p_{\rm f}/3$ for large
$n$, in a window containing the disk of radius three. Apply Proposition~\ref{prop:annulus} with upper time bound
$\Lambda=1$. Choose $\delta$ so small that the comparison loses less than
$1/5$ at either end, adds at most $bq_n$ steps and fails with probability
less than $p_{\rm f}/3$. The resulting cutoff crossing has displacement
greater than $1/2$. Finally, in the disk of radius three the expected
number of $\delta$-important marks up to time $\lambda_0$ is at most
$C\lambda_0/\alpha_4(\delta,1)$. Choose $0<\lambda_0\le1$ small enough that
this is less than $p_{\rm f}/3$. In the absence of these marks, the
cutoff crossing, stopped on its first exit, is critical. Hence the fast
event has probability at most $p_{\rm f}$. The event itself depends
only on the full configuration in $\overline{B(z,2+\eta)}$.

\emph{Counting the possible sequences of exits.}
Tile the plane with half-open squares of fixed diameter less than $1/2$.
Starting in a square $Q$, follow the path until it first leaves
the disk of radius two centered at the center of $Q$. This is one
complete step of the recording procedure. Take the exit square as the
next square and stop if there is no further exit. Every recorded step
contains a crossing of the corresponding annulus, and there are at most
a fixed number $D$ of possible next squares.

Skip to the last occurrence of the current square in the recorded
sequence and
retain the step leaving that visit, if there is one. Iterate in the
remaining sequence. The $h$ retained steps have distinct starting
squares and disjoint intervals of edges on the original path. Their
center displacements telescope, since a skipped loop begins and ends
in the same square. The initial offset and final incomplete step are
bounded, so $h\ge c_1L-C_1$ for displacement at least $L$. Although the
retained pieces need not meet at the same lattice sites, their combined
length is a lower bound for the original length.

Color the squares periodically with $s_{\rm col}$ colors so the determining
disks for distinct squares of one color are disjoint. For a
deterministic sequence with at least half of its starting squares
specified to be fast, at least $h/(2s_{\rm col})$ of the specified squares
share a color. Their events are independent. Counting the boundedly
many initial squares, at most $D^h$ sequences and at most $2^h$
choices of fast positions gives the bound
\[
 C\sum_{h\ge\max(0,c_1L-C_1)}
 \left(2D\,p_{\rm f}^{1/(2s_{\rm col})}\right)^h .
\]
Take $p_{\rm f}$ so small that the base is below $1/2$. Outside this
exceptional event at least half the retained steps each cost at least
$bq_n$. Choosing $b_0$ small and increasing $C$ for bounded $L$ proves
the first assertion.

\emph{Rescaling.}
Dilate space by $n/m$, so the mesh is $1/m$ and the effective time is
\[
 \lambda'=\lambda\,\frac{r_{1/n}}{r_{1/m}}
 \le C_\theta\Lambda s^{3/4-\theta}\le\lambda_0 .
\]
To see the first inequality, dilate the mesh $1/n$ by $n/m$.
The four-arm probability $\alpha_4(1/m,1)$ on the new mesh equals
$\alpha_4(1/n,m/n)$ on the original mesh. Thus by \eqref{eq:fourpower},
\[
 \frac{r_{1/n}}{r_{1/m}}
 = (m/n)^2\,\frac{\alpha_4(1/n,m/n)}{\alpha_4(1/n,1)}
 \asymp \frac{(m/n)^2}{\alpha_4(m/n,1)}
 \le C_\theta s^{3/4-\theta}
\]
for $0<\theta<3/4$, since $s/2\le m/n\le s$ for large $n$.
The new displacement
is at least $t/s$ and the possible starts are covered by
$C(1+A/s)^2$ unit squares. This proves \eqref{eq:rescaled}.
For fixed $s$, \eqref{eq:dyad} gives a strictly positive lower bound
on $q_m/q_n$. Taking $t=R-A$ now proves the last assertion.
\end{proof}

\subsection{Keeping the same two endpoints}\label{sec:endpoints}

For each common mark \(a\in\cA_n\), the two critical open arms
in the definition of \(\delta_0\)-importance, extended by one edge
to \(a\), meet only at \(a\). They remain open throughout the
deletion procedure for cutoffs at most \(\delta_0\). In particular,
even if \(a\) was initially closed, it is kept open by the reference
layer. We call these arms permanent.

\begin{lemma}[Two exits near an endpoint]\label{lem:twoexits}
Consider an intermediate graph containing two distinct reference
marks, their permanent arms and a simple open path between them.
If \(v\) is an interior vertex of the path and \(Q\) is a lattice
rhombus centered at \(v\) of positive coordinate radius and diameter less than
\(\delta_0\), there are
two open paths in \(Q\) from \(v\) to distinct boundary vertices
which meet only at \(v\).
\end{lemma}
\begin{proof}
In the open graph on \(Q\), adjoin a sink adjacent to all open
boundary vertices. If the assertion fails, Menger's theorem gives
a set \(S\subseteq Q\setminus\{v\}\) of at most one open vertex
separating \(v\) from the sink. In the graph on \(Q\setminus S\),
the component \(C\) of \(v\) misses the boundary. Every exit from
\(C\) in the entire graph therefore passes through \(S\).
Neither endpoint lies in \(C\), since an endpoint there would have
a permanent arm avoiding \(S\) and reaching the boundary, as
\(\diam Q<\delta_0\). Thus the given path must enter and leave
\(C\) through \(S\). If \(S\) is empty this is impossible. If
\(S=\{w_*\}\), the path visits \(w_*\) twice, contradicting simplicity.
\end{proof}

\fig{endpoints}{endpoints}{(a) After closing $v$, continue from $u$ through $a$ along either
permanent arm to reach the boundary. (b) Before closing $v$, suppose
that removing $w_*$ isolates the shaded component $C$ from the boundary.
A path from $a$ to $b$ through $v$ would visit $w_*$ twice.}

Figure~\ref{fig:endpoints} illustrates two different properties
needed at a deletion. \emph{Before}
closing \(v\), apply Lemma~\ref{lem:twoexits} to a rhombus of coordinate
radius comparable to \(h=r^\kappa\), taking \(r\) small enough that
its diameter is less than \(\delta_0\). These two exits give the
outer arms counted in \eqref{eq:ordinary}. \emph{After} closing
\(v\) we need exits from its particular path neighbors \(u,w\).
Trace the path from \(u\) towards its endpoint \(a\). If it reaches
\(a\) before the trial boundary, continue along a permanent open
arm from \(a\) to that boundary. The deleted site was initially
closed and is distinct from \(a\), so this arm avoids it. Do the
same on the \(w\) side. The two continuations may intersect, in
which case the test succeeds. If it fails, they belong to distinct
components reaching the boundary, as required by
Lemma~\ref{lem:failed}. This verifies the hypotheses behind both
counts in \eqref{eq:budget} without discarding either end.

\begin{proof}[Proof of Theorem~\ref{thm:cutoff}]
Fix \(A<\infty\), a tolerance \(\gamma>0\) and a desired additive
error \(e>0\) in units of \(q_n\). Write \(F=F_n(\lambda_n)\),
\(H=H_n(\lambda_n,\eps_n)\). We give a common deterministic window
for all pairs in \(\cA_n\cap B_A\).

By Lemma~\ref{lem:reference}, with arbitrarily high probability a
reference circuit surrounding \(B_A\) lies in a fixed larger disk.
From each candidate endpoint follow an infinite reference path to
its first hit of this circuit. Connecting along the circuit gives
paths for all pairs inside that disk. By \eqref{eq:localV} we may
choose a deterministic \(B<\infty\) so that, with total failure
probability below \(\gamma\), every pair has a reference competitor
of length at most \(Bq_n\). Hence the full-graph geodesics satisfy
this bound as well.

By Lemma~\ref{lem:escape} choose \(R\) large enough that, except
with probability at most \(\gamma\), every full path from \(B_A\)
to \(B_R^c\) has length greater than \((B+1)q_n\).
Fix this \(R\) before choosing the cutoff. Perform all the counts
and box estimates of Section~\ref{sec:surgery} in \(B_R\) with a
fixed outer margin. Choose \(0<\delta<\delta_0\) small enough for
the permanent-arm argument at every layer and so that
\(C_R\delta^\xi<\min\{1,e,\gamma\}\), increasing \(C_R\) to absorb
the geometric sums in the proof of Proposition~\ref{prop:annulus}.

Begin each pair with a simple full-graph geodesic. Use the same
layers \(r_0,\ldots,r_{k-1}\) as in Proposition~\ref{prop:annulus},
including the first layer starting from \(F\). At each layer process
every scheduled site in \(B_R\), erasing loops after each splice.
A detour may use a site scheduled for later deletion. At that
later step we apply the two exit arguments to the current simple path. By \eqref{eq:budget} and the geometric sum, outside
a further event of probability at most \(\gamma\) the total normalized
increase up to any stage is at most \(C_R\delta^\xi<\min\{1,e\}\).
Thus each successive path has length less than \((B+1)q_n\).
Every such path is still a full-graph path. It must therefore stay
in \(B_R\), even if the box for a splice went beyond that disk.
Consequently, closing all the deferred sites outside \(B_R\) at
the end of each layer leaves the entire path intact. This proves
inductively that all endpoint pairs can be repaired using the same
bounds. No union over random pairs is required.

The final paths lie in \(H_n(\lambda_n,\delta)\), hence also in
\(H\) as soon as \(\eps_n\le\delta\). Thus for each sufficiently
large \(n\), with probability at least \(1-3\gamma\),
\[
 0\le \max_{a,b\in\cA_n\cap B_A}
        \frac{D_H(a,b)-D_F(a,b)}{q_n}\le e.
\]
This gives the additive comparison since \(\gamma\) was arbitrary.

For the relative comparison fix \(0<\theta<3/4\) and take
\(0<t<\delta_0\). By
Lemma~\ref{lem:arms} the probability of two distinct reference
marks in \(B_A\) at distance less than \(t\) is at most
\(C_{A,\delta_0,\theta}t^{3/4-\theta}\). Next choose \(s\ll t\).
By \eqref{eq:rescaled} and \eqref{eq:dyad} we may take
\(b_s=b_0(t/s)c_\theta(s/2)^{d+\theta}\), since \(\lfloor sn\rfloor/n
\ge s/2\) for large \(n\). Then
\[
 \limsup_{n\to\infty}\P\left(
 \begin{array}{c}
   \exists\text{ full path from } B_A\text{ of displacement at least }t\\
   \text{and length less than }b_s q_n
 \end{array}\right)
 \le C(1+A/s)^2 e^{-ct/s}.
\]
For fixed \(t\) this bound tends to zero with \(s\).
Off the two exceptional events all distinct pairs have
\(D_F(a,b)\ge b_s q_n\). Their maximum relative error is bounded
by the maximum normalized additive error divided by \(b_s\).
Apply the additive comparison with \(t,s\) fixed and then let the
two exceptional probabilities tend to zero. This proves
\eqref{eq:cutoff}.
\end{proof}

\section{The joint limit of the marked network}\label{sec:network}

A window $W$ restricts the newly opened sites available to a path.
These include bridges that provide shortcuts within a single critical
cluster. All initially open sites remain available everywhere, so
even a single passage through a critical cluster may leave $W$ and
return to it.

For a finite family of windows, times and cutoffs, form the union of
the corresponding lists of marks. Include each location once, with
a label recording every list to which it belongs. In increasing order
of priority, write the discrete positions as $z_1^n,\ldots,z_{k_n}^n$
and their continuum counterparts as $z_1,\ldots,z_k$. Both lengths are
random. Given a critical open cluster $C_n$,
write
\[
 P_{C_n}(z)= C_n\cap\bigl(\{z\}\cup\{v:v\sim z\}\bigr)
\]
for the ports of $z$ on $C_n$. Define the cost of one passage through a
critical cluster by
\begin{equation}\label{eq:ports}
 W_{ij}^n
 =\frac{1}{q_n}\inf_{C_n}\ 
 \inf_{\substack{u\in P_{C_n}(z_i^n)\\v\in P_{C_n}(z_j^n)}}
 D_{C_n}(u,v),\qquad i\ne j.
\end{equation}
The infimum over an empty set is $+\infty$. Each passage leaves at most
two lattice steps uncounted, one at each end. If a mark was initially
open, it is itself an admissible port. A newly opened site may have
several ports even on a single cluster. Consecutive passages may then
use different ports on that cluster, producing a shortcut. A direct
edge between adjacent marks must be treated separately on the lattice.
For a fixed cutoff the probability of any such pair in $W$ tends to zero
by Lemma~\ref{lem:arms}.

In the limit a critical cluster is a compact metric space $(C,d_C)$
with a continuous projection $\pi_C:C\to\R^2$. Its points retain the side
from which a contact is approached. Consequently the fiber
$\pi_C^{-1}(z)$ need not be a singleton. Let $\cC$ be the family of
whole-plane critical open clusters with their normalized intrinsic
metrics. For distinct marked positions set
\begin{equation}\label{eq:fibers}
 w(z,z')=\inf_{C\in\cC}
 \inf_{\substack{\pi_C(u)=z\\\pi_C(v)=z'}} d_C(u,v).
\end{equation}
Only clusters of projected diameter at least $|z-z'|$ can contribute.

\begin{theorem}[Joint convergence of the network]\label{thm:network}
Fix a finite collection of positive cutoffs, bounded windows with
boundaries of zero area, and convergent sequences of nonnegative
deterministic times. These may include the reference parameters. Jointly with the
positions, times, priorities and membership labels of the marks, for
every $b\in(0,\infty)$ we have convergence in law of the arrays
\[
 \left(W_{ij}^n\wedge b,\ \ind_{\{W_{ij}^n<\infty\}}\right)_{i\ne j}
 \ \Longrightarrow\
 \left(w(z_i,z_j)\wedge b,\ \ind_{\{w(z_i,z_j)<\infty\}}\right)_{i\ne j}.
\]
All lists are restrictions of one marked critical configuration.
The resulting whole-plane weighted network is invariant in law under translations
and rotations and is mixing under each nonzero translation.
\end{theorem}

Here convergence of finite lists means convergence in the disjoint union
of the spaces of lists of each length. The separate indicator distinguishes
a long edge from a missing one. We first construct the common configuration.
We then prove that projecting an intrinsic point to a marked position
gives exactly the port condition in the limit.

\subsection{Radial cutoffs and shared clocks}

Write $\omega$ for the continuum critical configuration in the
quad-crossing topology and $\delta_v$ for a unit mass at $v$. Define
\[
 \mu_n^\delta=r_\eta\sum_{v\in\eta\T}
                 \ind_{\{Z^0(v)\ge\delta\}}\delta_v .
\]
Conditional on $\omega^0$, $\mu_n^\delta$ is the spatial intensity per
unit time of \emph{all} clock rings at $\delta$-important sites.
Only the first ring at each site produces a mark. The superscript
denotes a cutoff, distinguishing this pivotal measure from the time
constant $\mu_p$. The four arms start from neighbors of $v$, irrespective
of its color.
For cutoffs larger than one, all bounds on local counts or close
pairs below follow by domination by the counts at cutoff one.

\begin{proposition}\label{prop:radial}
For any finite set of fixed radii $\delta>0$, the measures
$\mu_n^\delta$ converge locally in law jointly with the critical
configuration. Their limits $\mu^\delta$ are diffuse, are measurable
functions of $\omega$, and transform by pushforward under every fixed
translation and rotation.
\end{proposition}
\begin{proof}
The pivotal measures of \cite[Theorem~4.3]{GPS13} refer to a fixed
outer boundary. Here that boundary moves with the site. Tile a rectangle $W$
by cells of diameter at most $h\ll\delta$. In each cell replace the
moving circle by two circles centered at the cell center of radii
$\delta+2h$ and $\delta-2h$. Four arms to the larger circle suffice,
and four arms to the smaller circle are necessary. Denote the two sums
of restricted measures by $L_n^h$ and $U_n^h$, respectively, so
$L_n^h\le\mu_n^\delta\le U_n^h$ on $W$.
For each cell one may use a smooth inner face containing it and then
restrict the measure to the cell. Cell boundaries have zero limiting
mass by the first moment bound. Lemma~\ref{lem:rate} converts the
normalization in \cite{GPS13} to $r_\eta$. For fixed $h$ both measures
therefore have limits determined by the same $\omega$.

The two counts can differ only when the four-arm radius is between
$\delta-4h$ and $\delta+4h$, for $\eta$ small enough. On $W$, translation invariance and Lemma~\ref{lem:rate} give
\begin{align}
 \limsup_{n\to\infty}\E[(U_n^h-L_n^h)(W)]
 &\le C_W\bigl((\delta-4h)^{-5/4}-(\delta+4h)^{-5/4}\bigr)
 \nonumber\\[-2pt]
 &\le C_{W,\delta}h .\label{eq:radialgap}
\end{align}
In particular there is no exceptional set of deterministic radii.
In a joint subsequential limit for dyadic $h$, every lower bound is
dominated by every upper bound. The gaps tend to zero almost surely by
\eqref{eq:radialgap} and summability. Testing against a countable
determining class identifies the unique intermediate measure and proves
measurability. The same argument applied on a larger rectangle to a
partition and its image under an isometry, together with
\cite[Theorem~6.1]{GPS13}, gives the claimed covariance.

For $0<\theta<3/4$, the two-point estimate of Lemma~\ref{lem:arms} gives
\[
 \limsup_n \E\big[(\mu_n^\delta\otimes\mu_n^\delta)
       \{(x,y)\in W^2:0<|x-y|<t\}\big]
 \le C_{W,\delta,\theta} t^{3/4-\theta}.
\]
Indeed, one may weight the two distinct sites by $r_\eta^2$ in place
of the probability of two independent rings by time one. The diagonal
contributes $r_\eta\E\mu_n^\delta(W)=o(1)$. Apply lower semicontinuity
to the open $t$-neighborhood of the diagonal in an open rectangle and
let $t\downarrow0$. The expected sum of squared atom masses is zero.
\end{proof}

\paragraph{Clocks shared across levels.}
Order the finitely many radii from largest to smallest, denoting them
temporarily by $\rho_0>\cdots>\rho_J$. Write
$\nu_n^j=\mu_n^{\rho_j}$ and $\nu^j=\mu^{\rho_j}$, with
$\nu_n^{-1}=\nu^{-1}=0$. The inequalities $\nu_n^{j-1}\le\nu_n^j$
hold because the sets of eligible sites are nested. Testing against
nonnegative continuous functions of compact support shows that these
inequalities persist in the joint limit. Given $\omega$, take
independent Poisson processes of intensity
\[
 (\nu^j-\nu^{j-1})(dz)\,dt\,du,\qquad
 t>0,\quad 0<u<1,\quad 0\le j\le J .
\]
A point $(z,t,u)$ of process $j$ occurs at all levels $i\ge j$ with
the same time $t$ and priority $u$. The positions retained at time
$\lambda$ for radius $\delta$ form $\cM(\lambda,\delta)$.

To verify the joint law, take nonnegative continuous tests $f_i$
supported in a bounded window $W$ and time interval $[0,\Lambda]$.
Write $F_j=\sum_{i=j}^J f_i$. Since the first ring has density
$r_\eta e^{-r_\eta t}$ for $t>0$, a site first eligible at level $j$
contributes to the conditional Laplace functional the factor
\[
 1-r_\eta\int_0^\Lambda\!\int_0^1
         (1-e^{-F_j(v,t,u)}) e^{-r_\eta t}\,du\,dt .
\]
Taking logarithms and summing over sites gives
\[
 -\sum_{j=0}^J\int (1-e^{-F_j(z,t,u)})
       \,(\nu_n^j-\nu_n^{j-1})(dz)\,dt\,du
       +O_\Lambda\bigl(r_\eta\nu_n^J(W)\bigr).
\]
The error tends to zero in $L^1$. This argument remains valid after
multiplication of the conditional functional by any bounded continuous
test of jointly converging critical data. Inserting an intermediate
radius simply splits one Poisson process into two, giving consistency.
For a decreasing sequence of cutoffs we can take successive
independent increments directly. This suffices for the dyadic levels
used below.

For simultaneous nesting, first realize the lists for all positive
rational cutoffs. At any $\delta>0$ take the intersection over
rational $r<\delta$, retaining times and priorities. To check the law
at a fixed $\delta$, adjoin that level by finite-list consistency.
In a bounded space-time window, the expected number of extra marks
at $r$ is at most $C(r^{-5/4}-\delta^{-5/4})$, by the first-moment
argument of \eqref{eq:radialgap}. This tends to zero as $r\uparrow\delta$,
so the intersection agrees almost surely with the adjoined level.

The first moment bound gives
$\E\mu^\delta(A)\le C_\delta\operatorname{area}(A)$ for every
bounded Borel set $A$. Hence almost surely no mark lies on any of the
prescribed window boundaries. The time and priority laws have no
atoms, and distinct marks have distinct positions almost surely by
Proposition~\ref{prop:radial}. Restricting the lists to these windows,
cutting them at converging times and sorting by priority therefore
preserve convergence.

\subsection{Metric clusters in the same critical configuration}

We describe the coupling in some detail because the marks in
\eqref{eq:fibers} are sampled from the configuration that determines
the costs. Separate marginal convergence of the metrics and the marks
would leave their dependence undetermined.

In this subsection and the next we consider critical clusters of
both colors, using the graph distance within each cluster.
An uncolored list retains these clusters but omits their color labels. Let $Q$ be a rhombus of integer side length $R$ in lattice coordinates,
with a corner in $\T$. Use the half-open convention of \cite{DMMY} and
take the graph induced in $Q$. For interfaces, impose closed exterior
boundary conditions. We call a cluster interior if its projection is
compactly contained in $Q$. All diameter thresholds on clusters below
refer to the projected sets.

\begin{lemma}\label{lem:jointbox}
In any finite collection of these boxes the interior macroscopic
clusters, with their planar projections and rescaled intrinsic metrics
$q_n^{-1}D_{C_n}$, converge jointly with the critical crossing field and
the measures of Proposition~\ref{prop:radial}. The limiting uncolored
metric clusters are functions of the crossing field. Here one may
restrict to clusters of diameter above a continuity threshold and
at positive distance from the boundary, with the latter margin also
chosen at a continuity point. One can work
simultaneously in a countable exhaustion by such boxes.
\end{lemma}

\begin{proof}
We detail how to combine the couplings in the cited convergence results.
On a countable determining family of continuity quads compactly contained
in $Q$, the box and whole-plane crossing indicators agree on the lattice.
In every joint limit the box crossing field is thus the restriction of
$\omega$. In this same joint limit, the crossing field in the box is
the one induced by its nested interface loops $\Gamma_Q$
\cite[Section~2.3]{GPS13}. Conversely, \cite[Theorem~6.10]{HS}
recovers these loops from the crossing field. We use the domain
formulation in \cite[Section~2.4.1, Theorems~2.4 and~2.6]{DMMY},
transporting the result from the disk and interchanging colors if
necessary. Loop convergence retains the order of traversal up to
reparametrization.

For clarity, the auxiliary path distance of \cite[(1.5)]{DMMY} is
the infimum of the diameters of admissible paths, which may not cross
an interface loop. Completion in this distance keeps distinct prime
ends at the same planar point. The normalized graph distance converges
to a different metric $d_C$ on this space. By
\cite[Propositions~3.1, 3.4, Sections~4 and~8.8, and Corollary~3.13]{DMMY},
the path spaces with projections are identified in the interface coupling,
and every subsequential limit of the graph metrics on them is the
canonical geodesic metric.
Rescaling the unit box gives the same normalization in $Q$ because
$q_{Rn}/q_n\to R^d$ by \eqref{eq:fixedratio}.

The Gromov--Hausdorff topology with a marked projection
(GHf in \cite{DMMY}) gives correspondences covering
both spaces whose distance distortions and uniform projection errors
go to zero. In particular the projected compact sets converge in
Hausdorff distance. For each $a>0$ the number of clusters of diameter
larger than $a$ is tight. Cover $Q$ by a finite family of disks of
radius $a/16$. Many clusters meeting one such disk and of diameter
larger than $a$ give many disjoint crossings of a fixed surrounding
annulus, at least half in one color. RSW and the BK inequality give
an exponential tail. We can therefore use finite unordered lists
above any continuity threshold $a$, excluding only countably many
thresholds with a positive chance of equality. This also avoids any
ordering convention for tied diameters. In these uncolored lists
we retain the projections of boundary clusters as well. This will
allow us to exclude them from the tests for the colors of interior
clusters.

To see why this is a joint identification, take any convergent
subsequence of the array. Within each rescaled box adjoin the
interfaces and the path and graph metrics in the countable family of
auxiliary domains used in \cite[Section~3.3]{DMMY}.
Proposition~3.2 there gives tightness in each domain. By diagonal
extraction all these variables have a joint limit along a further
subsequence, without changing the law of the original limiting array.
The identification in
\cite[Theorems~2.14 and~3.12, Corollary~3.13 and Section~8.8]{DMMY} takes place on those spaces,
with the same interfaces. Uniqueness of the geodesic CLE metric
\cite{MY} leaves one deterministic multiplicative constant.
The local absolute continuity argument in \cite[Section~8.8]{DMMY}
transfers this same factor to all clusters. The convention in
Appendix~\ref{app:scale} fixes it independently of the subsequence.
Thus the conditional law of the normalized metrics given $\Gamma_Q$
is concentrated on the canonical choice. Both $\Gamma_Q$ and the pivotal measures
are functions of $\omega$.
Each of these almost sure identities persists in the joint
subsequential limit by projection to the variables it involves.
This identifies the joint law, first for finitely many boxes and
then, by diagonalization, for a countable exhaustion.
\end{proof}

\begin{lemma}[Recovering the colors]\label{lem:color}
The colors of matched interior clusters converge jointly with the
objects in Lemma~\ref{lem:jointbox}. The limiting color can be read
by an annulus test away from contacts with other macroscopic clusters.
\end{lemma}

\begin{proof}
Use an almost surely convergent realization along a subsequence, keeping
the interface loops as well as the metric clusters. Let $K=\pi_C(C)$
be an interior cluster projection of positive diameter. By the
construction of the prime-end space in \cite[(1.5)]{DMMY} and
\cite[before Theorem~1.7]{MY}, $K$ contains a point $x$ on no loop.
Indeed, each component is obtained by completing a class of points
off the loops at finite path distance from one another.

We claim that no other positive-diameter cluster projects to $x$.
Suppose two matched discrete clusters $A_n,B_n$, with $A_n$ matching
$C$, both come arbitrarily close to $x$. The union of the hexagonal cells of $A_n$,
including their boundaries, has boundary consisting of disjoint polygonal Jordan
curves, since precisely three hexagons meet at every corner.
For large $n$ these curves are complete interface loops in $Q$ since
$A_n$ stays away from the boundary. The centers and joining edges of
$B_n$ lie in one component of the complement of that union.
Its boundary loop separates the two clusters. If this component is
unbounded the loop surrounds $A_n$, and if it is a hole the loop
surrounds $B_n$. Thus its diameter stays bounded away from zero.
It meets a segment between centers of $A_n$ and $B_n$ tending to $x$.
Loop convergence and local finiteness above each positive diameter
give a limiting loop through $x$, a contradiction.

Enumerate triples $(a,c,s)$ from countable dense sets, using only
continuity thresholds $a$ for the projected diameters. A test is
eligible if $12a<\diam K$, $0<s<a/8$, $\overline B(c,2a)$ lies in
the interior of $Q$, $K$ meets $B(c,s/2)$ and extends outside
$\overline B(c,3a)$, and every other projection of diameter greater
than $a$ misses $\overline B(c,2s)$.

To see that such a test exists, choose $a$ with $12a<\diam K$ and
$5a<\dist(x,\partial Q)$. The finitely many other projections above
$a$ all stay a positive distance from $x$. Take $s$ small and $c$ so
close to $x$ that $x\in B(c,s/2)$, as in Figure~\ref{fig:shields}(a).
The point $x$ serves only to prove existence. The index $J$ of the first
eligible test is measurable from the projected clusters alone.

The strict margins persist under discrete matching. An open arm from
radius $s$ to $2a$ about $c$ then occurs exactly when the matched cluster
is open, since any cluster supporting such an arm has diameter greater
than $a$ and meets $B(c,2s)$. For each fixed test $j$ the discrete and
limiting open-arm indicators $I_j^n,I_j$ agree with probability tending
to one by \cite[Lemma~2.9]{GPS13}. For the random index $J$ we have
\[
 \P(I_J^n\ne I_J)\le \P(J>m)+
                   \sum_{j=1}^m \P(I_j^n\ne I_j).
\]
Let $n\to\infty$ and then $m\to\infty$. Any two eligible tests almost
surely give the same limiting color. Indeed, their discrete versions
eventually test the same cluster and both indicators converge in
probability. There are only countably many tests.
This argument applies to their union with any fixed rotated or
translated family of tests. Truncating the tight cluster count gives
the simultaneous assertion.
\end{proof}

\fig{shields}{shields}{(a) The blue annulus tests for an open arm from $s$ to $2a$ about
$c$. The enlargement shows $x\in K\cap B(c,s/2)$. Of the projections
of diameter greater than $a$, only $K$ meets the dashed disk $B(c,2s)$.
The cluster continues beyond the drawing. (b) Each inner circuit confines
clusters of the opposite color meeting $B_A$. The outer closed circuit
keeps entire interface loops visiting $B_{2M}$ inside $Q$. Only panel
(b) uses compressed radii.}

\subsection{Passing from a box to the plane}

\begin{lemma}[Localization of whole clusters]\label{lem:shields}
Given $A<\infty$ and $\gamma>0$, one can choose $M>4A$ and then
a deterministic box $Q\supset B_{4M}$ so that, with probability at
least $1-\gamma$, the clusters meeting $B_A$ have the same projections,
colors and intrinsic metrics in $Q$ and the plane, and are contained
in $B_{M/2}$. This holds on the lattice for all sufficiently large $n$
and in the coupled continuum limit for positive-diameter clusters.
\end{lemma}

\begin{proof}
Figure~\ref{fig:shields} shows the two localization steps.
Take two disjoint groups of $k$ well-separated fixed-ratio annuli
between $B_{2A}$ and $B_{M/2}$. Seek a closed circuit in one group
and an open circuit in the other. Each circuit confines clusters of
the opposite color that meet $B_{2A}$. In particular no competing
path in such a cluster can leave $Q$. Next seek a closed circuit
in a third group of $k'$ annuli between $B_{3M}$ and $\partial Q$.
The open side of an interface follows a single open cluster.
Every interface visiting $B_{2M}$ is therefore the same \emph{entire
ordered loop} in the box and the plane. This explains the use of the
outer circuit in addition to those confining the clusters.
By RSW and independence the failure probability is at most
$2(1-c)^k+(1-c)^{k'}$, which can be made smaller than $\gamma$.

Include the three success indicators and the whole-plane loops
in the joint subsequential coupling, using \cite{CN} and
\cite[Section~2.3]{GPS13}. On the limiting success event the discrete
success indicators eventually equal one. Every positive-diameter
limiting loop entering $U=B_M$ is approached by discrete loops of
diameter bounded below entering $B_{2M}$. These loops occur in both
ensembles. Applying this in both directions, and then letting the
diameter threshold decrease to zero, identifies all loops and ordered
strands in $U$. The box clusters meeting $B_A$ stay in $B_{M/2}$ by
the first two circuits and convergence of their projections. Here
the annuli may be chosen with strict margins from both bounding circles.

By \cite[Theorems~1.7 and~1.8]{MY}, the collection of internal metrics
in $U$, with its projections, is a measurable function of these
strands which is the same for the two ambient domains. The common
multiplicative constant was fixed in Lemma~\ref{lem:jointbox}.
Each box cluster under consideration lies entirely inside $U$,
so its internal metric in $U$ is its full metric. The corresponding
plane cluster cannot extend outside $U$, since a geodesic to the
exterior would first extend its internal component past $B_{M/2}$.
This also rules out an additional plane component meeting $B_A$.
The annulus tests of Lemma~\ref{lem:color} can be taken within $U$,
and give the same colors. This agrees with the whole-plane description
by projected cluster sets in \cite[Theorems~2.3 and~6.1]{CCK}.

For completeness, these couplings identify the data measurably on
one plane. For each integer $A$ use the construction with summable
failure probabilities along a sequence of boxes. Almost surely the
interior lists in these boxes eventually give the plane lists meeting
$B_A$ above each positive continuity threshold. Thus they are
determined by $\omega$. Equivalently, the plane loops on each bounded
region are recovered from the ordered loops in these boxes by the
outer circuit argument. This ensures compatibility as $A$ increases.
\end{proof}

\subsection{From nearby points to actual ports}

The condition $\pi_C(u)=z$ in \eqref{eq:fibers} is delicate under
convergence with projections. We first penalize the displacement of
a proposed endpoint, and then show how to reach a genuine lattice port
from a near minimizer.

\begin{lemma}[A five-arm bound]\label{lem:ports}
Fix a bounded window $W$, a cutoff $\delta>0$ and a time bound
$\Lambda$. For $\eta\ll s\ll h\ll\delta$, call a mark
$z\in\cM_n(\Lambda,\delta)$ bad if some critical open site
$u\in B(z,s)$ is connected by a critical open path to the exterior
of $B(z,h)$, yet no critical open path confined to $B(z,h)$ and
its outer vertex boundary joins $u$ to a port of $z$.
For $0<\theta<3/4$,
\begin{equation}\label{eq:badport}
 \limsup_n\P(\text{some mark in } W\text{ is bad})
 \le C_{W,\delta,\Lambda,\theta}(s/h)^{3/4-\theta}.
\end{equation}
\end{lemma}
\begin{proof}
As in Figure~\ref{fig:ports}, follow the four alternating arms at $z$
up to their first exits from
$B(z,h)$. Stop the open path from $u$ in the same way. It avoids the
two closed arms. If it meets either open arm we can follow that arm
back to a port, so on the bad event there are five disjoint arms,
three open and two closed, from $2s$ to $h/2$. Retaining four arms in
the disjoint inner and outer annuli and requiring a ring at $z$ gives,
after summing over possible centers, the bound
\[
 C_W\eta^{-2}\Lambda r_\eta\,
 \alpha_4(\eta,s)\,\alpha_5^{\rm mix}(2s,h/2)\,\alpha_4(h,\delta)
 \ \lesssim_{W,\delta,\Lambda}\
 \frac{\alpha_5^{\rm mix}(2s,h/2)}{\alpha_4(s,h)} .
\]
Here $\alpha_5^{\rm mix}$ is the sum of the critical five-arm
probabilities over the cyclic orders of three open and two closed arms. We used quasi-multiplicativity for four arms. The exponent
difference is $2-5/4=3/4$ by \cite{SW} and \cite[Lemma~2.2]{DMMY}.
\end{proof}

\fig{ports}{ports}{(a) Follow the blue path from $u$ to the contact, then the
green arm back to a port of $z$. (b) If the blue path exits $B(z,h)$
without meeting either green arm, it contributes a fifth arm across
the shaded annulus. The three open arms and two closed arms are
disjoint there.}

Fix a cap $b>0$ and a lower bound $t>0$ on the separation of two
marked positions $x,y\in W$. Choose $B_A$ containing a fixed neighborhood
of $W$ and take $M,Q$ from Lemma~\ref{lem:shields}.
For the moment let $\cC(Q)$ denote the open clusters in $Q$.
Set $r(C)=\max_{u\in C}|\pi_C(u)|$ and choose a continuous function
$\chi$ taking values in $[0,b]$, zero on $[0,M/2]$ and equal to $b$
on $[M,\infty)$. For $\ell>0$ define
\begin{equation}\label{eq:penalty}
 \begin{split}
 G_{\ell,Q}(x,y)=b\wedge\inf_{\substack{C\in\cC(Q)\\u,v\in C}}
 \big\{&d_C(u,v)+\chi(r(C))\\
       &+\ell\big(|\pi_C(u)-x|+|\pi_C(v)-y|\big)\big\}.
 \end{split}
\end{equation}
The function $\chi$ ensures that only interior clusters matter, even
on a failure of the circuit event. Define $G_{\ell,Q}^n$ analogously
with $q_n^{-1}D_{C_n}$ and the inclusion map. When $s=b/\ell<t/2$,
each candidate of cost below $b$ has projected diameter at least
$t-s>t/2$. We can restrict to a finite list above a continuity threshold
$a<t/2$. Only clusters contained in $B_M$ can lower the cost, and
a cluster approaching $r(C)=M$ contributes a value tending to the cap.

At fixed $\ell$ this minimum is continuous under the matching of
Lemma~\ref{lem:jointbox} with the colors of Lemma~\ref{lem:color}.
A metric distortion $e$ and projection error $e'$ change the minimum
by at most $e+2\ell e'$ plus the modulus of continuity of $\chi$ at
$e'$. Moving $x,y$ costs at most $\ell$ times the sum of their
displacements. As $\ell\uparrow\infty$ the minimum increases to the
capped minimum over the exact fibers, including the penalty $\chi$.
Indeed, if its limit is below $b$, extract a fixed cluster and then
a converging pair of points by compactness. The displacements tend to
zero. The reverse inequality follows by testing the exact fibers.
On the circuit event the limiting cost is $w(x,y)\wedge b$ since
every relevant cluster meets $B_A$ and stays in $B_{M/2}$.

Let $\Omega_{n,Q}(h)$ be the largest normalized graph distance in $Q$
between two critical open sites joined there by a critical open path
of diameter at most $3h$, with value zero if there is no such pair.
By \cite[Proposition~3.11]{DMMY} and the
fixed-box rescaling,
\[
 \Omega_{n,Q}(h)=O_{\P,Q}(h^{1/4})
\]
meaning that $\Omega_{n,Q}(h)/h^{1/4}$ is tight uniformly in $h$
and all sufficiently large $n$. Take $s=b/\ell$ and $h=\sqrt{s}$, with
$h\ll t\wedge\delta$ and $\delta$ the smallest cutoff. On the circuit
event, outside the exceptional event in \eqref{eq:badport}, we have
simultaneously for all pairs at separation at least $t$, writing
$G^n=G_{\ell,Q}^n(z_i^n,z_j^n)$,
\begin{equation}\label{eq:portsandwich}
 G^n-2\ell\eta\ \le\ W_{ij}^n\wedge b\
                    \le\ G^n+2\Omega_{n,Q}(h).
\end{equation}
For the first inequality, genuine ports have displacement at most
$\eta$. On the circuit event, a cluster supplying these ports meets
$B_A$ and stays in $B_{M/2}$, so its penalty $\chi$ vanishes.
For the second, if $G^n<b$, the cluster joining the two
candidate points must exit each $h$-disk. By Lemma~\ref{lem:ports}
each point reaches a genuine port on its own cluster by a path of
diameter at most $3h$. Attach the two shortest connections in that
cluster. When $G^n=b$ the second inequality holds automatically.

\subsection{Joint convergence and symmetries}

\begin{proof}[Proof of Theorem~\ref{thm:network}]
Use a common window, smallest cutoff and largest time for all the
lists. At fixed $b,t,\gamma$ choose $M,Q$ as above.
By Lemma~\ref{lem:arms} we can bound the number of marks outside
an event of arbitrarily small probability, and the probability of
a pair closer than $t$ has upper limit $O(t^{3/4-\theta})$.
Let $d_{\rm sep}$ be the minimum separation of distinct positions in
the union of the lists, with value $+\infty$ for fewer than two marks.
Choose $t$ at a continuity point of its limiting distribution. On both
sides replace the entire cost array by a fixed dummy value when
$d_{\rm sep}\le t$. For fixed $\ell>2b/t$, the conditional Laplace
functional and joint critical convergence then give joint convergence
of the truncated array of penalized costs in \eqref{eq:penalty} and
the marked lists. First let
$n\to\infty$ and then $\ell\to\infty$ in \eqref{eq:portsandwich}.
The error $2\ell\eta$ vanishes in the first limit, and the connection
error and the probability in \eqref{eq:badport} vanish in the second.
On each side a Lipschitz test bounded by one in absolute value incurs an
error at most $2\gamma$ from the localization event. Let $\gamma$ and
then $t$ tend to zero. This proves the assertion for the capped costs.

To recover the finite-edge indicators, keep the same localization and
separation bounds. A cluster supplying both ports has projected
diameter at least $t-2\eta>t/2$ for large $n$, and at least $t$ in
the limit. Every finite edge weight is thus bounded by the largest
normalized intrinsic diameter in the finite list of relevant clusters.
These maxima are tight on the lattice by the metric convergence, and
are finite almost surely in the limit. Choose arbitrarily large $L$
outside the atoms of the finite edge laws. Convergence with cap $L+1$
gives joint convergence of the indicators of costs at most $L$, as
well as of the costs capped at any fixed $b<L$. Tightness allows us
to replace these indicators by those of finiteness, with error tending
to zero as $L\to\infty$. Removing localization and separation as before
gives the full assertion.

Finally the whole-plane loop and crossing fields have a jointly
translation- and rotation-invariant law by \cite{CN} and
\cite[Section~2.3]{GPS13}. The radial measures transform covariantly by
Proposition~\ref{prop:radial}. The colors transform covariantly by the
annulus tests, and the intrinsic metrics by \cite[Theorems~1.7
and~1.8]{MY}. Both the conditional marking and the infimum in
\eqref{eq:fibers} commute with these isometries.

For mixing, start with crossing and marking data in two bounded
windows, using finitely many cutoffs and a bounded time interval. On the lattice these are
independent in windows separated by more than twice the largest
cutoff plus a mesh margin. Independence passes to the joint limit.
Such local data generate the marked field. Approximation in $L^2$
by bounded functions of local data therefore proves mixing under
iteration of any nonzero translation. The weighted network is a
measurable translation-equivariant function of this field, hence also
mixing.
\end{proof}

\clearpage
\section{From finite networks to the limit shape}\label{sec:longrange}

Fix a deterministic sequence $\lambda_n\in[\lambda_{\rm r},\Lambda]$
with $\lambda_n\to\lambda>\lambda_{\rm r}$. For a vanishing cutoff
$\eps_n>0$ we discard finitely many terms so that $\eps_n\le\delta_0$.
Theorem~\ref{thm:network} describes a finite list of possible transitions.
Two issues remain. Membership in an infinite cluster depends on the entire
configuration, and a long geodesic can choose its successive exit points after
seeing the environment. We address the first issue by surrounding a window
with two circuits. For the second we use circuits whose \emph{lengths} are
controlled as well.

\subsection{Anchors in the limiting network}

Write $\cM^{\rm ref}=\cM(\lambda_{\rm r},\delta_0)$ for the limiting
reference marks, and $\cM^j=\cM(\lambda,\delta_j)$ for the marks at
time $\lambda$ with cutoff $\delta_j=2^{-j}\delta_0$, $j=0,1,\ldots$.
Write $U_z=u$ for the priority of the point $(z,t,u)$. The shared
clocks give
\[
 \cM^{\rm ref}\subseteq\cM^0\subseteq\cM^1\subseteq\cdots .
\]
The first inclusion advances the time from $\lambda_{\rm r}$ to
$\lambda$ at cutoff $\delta_0$. Each subsequent inclusion halves the
cutoff at the same time $\lambda$. Join two reference marks when their
limiting weight $w(z,z')$ is finite. Give a reference mark the
\emph{infinite label} if it is connected by finite chains in this reference
network to marks arbitrarily far away. Among the marks so labeled choose
$a(x)$ by minimizing $|z-x|+U_z$, with the same tie rule as for $a_n(x)$.
We verify below that these choices exist almost surely.

Define
\begin{equation}\label{eq:chainslimit}
 T_j(x,y)=\inf_{\substack{z_0=a(x),\,z_k=a(y)\\
                       z_0,\ldots,z_k\in\cM^j}}
                \sum_{i=1}^k w(z_{i-1},z_i),
 \qquad
 T_*(x,y)=\lim_{j\to\infty}T_j(x,y).
\end{equation}
The infimum runs over finite chains with consecutive marks distinct. We
allow the empty chain between identical anchors. As the cutoff decreases,
more chains become admissible, so $T_j(x,y)\downarrow T_*(x,y)$.
Concatenating chains gives the triangle inequality, which passes to
the limit. These are semimetrics since distinct points can share an anchor.

\begin{lemma}[Convergence at finitely many anchors]\label{lem:anchors}
Take deterministic $x_{i,n}\to x_i$ for $1\le i\le k$, and let
$a_{i,n}=a_n(x_{i,n})$. For each of the following choices of $(G_n,T)$,
\begin{equation}\label{eq:graphchoices}
\begin{array}{c|c}
 G_n & T\\ \hline
 F_n(\lambda_n) & T_*\\
 H_n(\lambda_n,\eps_n),\quad \eps_n\to0 & T_*\\
 H_n(\lambda_n,\delta_j),\quad j\ \text{fixed} & T_j
\end{array}
\end{equation}
we have
\begin{equation}\label{eq:finitelimit}
 \big(q_n^{-1}D_{G_n}(a_{i,n},a_{l,n})\big)_{i,l\le k}
 \ \Longrightarrow\ \big(T(x_i,x_l)\big)_{i,l\le k}.
\end{equation}
The convergence is joint for any finite collection of these choices, and
the expectations of the individual entries converge. Any finite family
of fixed cutoffs in $(0,\delta_0]$ can be added to the list, with
the corresponding chain costs in~\eqref{eq:chainslimit}.
\end{lemma}

\begin{proof}
\emph{Paths using marks in a window.}
Fix a bounded window $W$ with null boundary for the limiting intensity,
a cutoff $\delta>0$ and a time $\lambda'\in[0,\Lambda]$. With probability tending
to one no two marks in $W$ are neighbors. Indeed, requiring four arms
at just one end of a neighboring pair and both clocks to ring gives
\[
 \E\,\#\{\text{adjacent marked pairs in }W\}
 \le C_W\eta^{-2}(\Lambda r_\eta)^2\alpha_4(\eta,\delta)
 \le C_{W,\delta,\Lambda}r_\eta\longrightarrow0 .
\]
Put $S_W=\cM_n(\lambda',\delta)\cap W$ and $K=\#S_W$. For two
marks in $S_W$ let $D_W$ be their graph distance on $O_0\cup S_W$
and $s_n$ their minimum chain weight using \eqref{eq:ports} on $S_W$.
Thus a critical passage may leave $W$. A newly opened site must lie
in $W$, even if the path uses it to return to the same cluster.
On the event of no adjacent marks, the two notions of connectivity agree,
and whenever the marks are connected,
\begin{equation}\label{eq:stepgap}
 s_n\ \le\ q_n^{-1}D_W\ \le\ s_n+2(K-1)/q_n .
\end{equation}
For the first inequality split a path at successive newly opened sites,
including its given endpoints. For the other, erase loops in a minimizing
chain. Each of its at most $K-1$ edges can be realized by a critical path
between ports and at most two steps attaching the ports to their marks.
This argument permits a return to a previously used critical cluster.
For fixed $W$ and cutoff, $K$ is tight.

\emph{Identifying the infinite labels.}
Fix an inner disk $B_A$. Append to each reference mark there the indicator
of membership in $\cC_\infty(H_{\rm r})$. This is additional information
beyond the list labels in Theorem~\ref{thm:network}. Write $I_n$ for
the vector of these indicators in priority order. For $A<s<S$ form
a graph on the reference marks in $B_S$, joining $i,j$ when
$W^n_{ij}<\infty$. Let $E^n_{s,S}$ record for each reference mark in $B_A$ whether
it is connected in this graph to a mark in $B_S\setminus B_s$.
The critical parts of a connection may leave $B_S$.
For all large $s$ and every fixed $S\ge Cs$,
\begin{equation}\label{eq:labeltest}
 \limsup_{n\to\infty}\P(I_n\ne E^n_{s,S})\le C e^{-c s}.
\end{equation}
Indeed, the circuit construction in Lemma~\ref{lem:reference}, applied
at a sufficiently small fixed multiple of $s$, gives a circuit of the
infinite reference cluster inside $B_{s/2}$ surrounding $B_A$. Every
successful test yields a path crossing that circuit. Conversely, apply
the construction at radius $2s$. The outer closed walk lies in
$B_{Cs}\setminus B_{2s}$, contains a reference mark and includes a simple
circuit surrounding $B_{2s}$. An infinite path from a labeled mark meets
this circuit before leaving $B_{Cs}$. Follow the walk from the intersection
to its mark. Splitting the resulting path gives the required chain, except
on the vanishing event of adjacent marks. The exponential bounds here
use only the geometric part of the circuit construction.

On a countable exhaustion by disks of null boundary intensity, take a
joint subsequential limit of the tables and appended indicators.
Tightness follows from Theorem~\ref{thm:network} and finiteness of the lists
once their sizes are fixed. For fixed $s,S$ the limiting marks almost surely avoid the boundary
circles and the deterministic time thresholds. The test is therefore
almost surely continuous in the positions, times and connectivity
indicators, so \eqref{eq:labeltest} passes to the limit.
For fixed $s$ the tests increase as $S\to\infty$. Their limit asks
whether some finite chain reaches a mark outside $B_s$. Now let
$s\to\infty$. These latter tests decrease to the infinite label.
Since the list in $B_A$ is finite, we may pass to both limits in the
mismatch probabilities. The bound $Ce^{-cs}$ is independent of $S$
and then tends to zero, identifying the appended indicators.

All marks with the infinite label belong to a single component. Indeed,
with probability at least $1-Ce^{-cs}$ all the discrete labeled marks
of $B_A$ connect within $B_{Cs}$ to the same outer circuit by their
infinite paths. The same finite connectivity test and passage to the
limit give the assertion as $s\to\infty$, followed by a countable
exhaustion in $A$. The displacement tail of Lemma~\ref{lem:reference}
shows that the probability of finding no labeled mark in a disk about
the origin tends to zero with its radius. Hence the limiting labeled
set is nonempty almost surely. It is locally finite, so all the minima
defining $a(x)$ are attained and all the costs in~\eqref{eq:chainslimit}
are finite. For finitely many prescribed locations we may restrict the
minimization to a deterministic disk at arbitrarily small probability
cost. Condition on the unordered marked positions, their times and
their connectivity, before sorting by priority. The priorities remain
independent and uniform, so the minimizer for each prescribed location
is almost surely unique. The gap to any
other candidate in this finite set is positive, so converging locations
give the same matching of anchors.

\emph{Shortest paths and removal of the cutoff.}
At a fixed layer the moment bound~\eqref{eq:moment} gives a common
budget $Bq_n$ for all the distances under consideration, with arbitrarily
high probability. By Lemma~\ref{lem:escape} and its rescaling, we can
choose a deterministic window so large that, with the same precision,
every path within this budget starting at any of the anchors stays in
the window. On this event a shortest path uses only marks in the
window, so the restricted and unrestricted distances agree.
For a finite table the shortest path cost capped at $B$ is the capped
minimum of finitely many sums along simple chains. Edge weights can be
capped above $B$, retaining their connectivity indicators. We may therefore
apply Theorem~\ref{thm:network} and~\eqref{eq:stepgap}. The error
$2(K-1)/q_n$ tends to zero in probability by tightness of $K$.
On the limiting side
the restricted costs decrease to $T_j$ on enlarging the window, since
each finite chain lies in some window. Letting the window and the budget
increase proves the fixed-layer assertion.

For any $u>0$, writing $H^j_n=H_n(\lambda_n,\delta_j)$ and $F=F_n(\lambda_n)$,
we have
\[
 \lim_{j\to\infty}\limsup_{n\to\infty}
 \P\left(\max_{i,l}
 \frac{D_{H^j_n}(a_{i,n},a_{l,n})-D_F(a_{i,n},a_{l,n})}{q_n}
 >u\right)=0 .
\]
Otherwise we could select $j_k,n_k\to\infty$ contradicting
Theorem~\ref{thm:cutoff}, after restricting the anchors to a fixed large
disk by their displacement tails. Since $T_j\downarrow T_*$, approximation
by a common fixed layer proves the full-graph assertion, jointly with
the previously fixed layers. Another application of Theorem~\ref{thm:cutoff}
covers arbitrary $\eps_n\to0$. The common $5/4$ moment bound
in~\eqref{eq:moment} gives uniform integrability.
\end{proof}

\subsection{The continuum time constant}

For any row of~\eqref{eq:graphchoices}, the semimetric $T$ is an
equivariant measurable function of the weighted field. Indeed its
construction uses countably many finite-chain tests, minima and limits.
For each unit vector $e$, the array $T(ke,me)$, $0\le k\le m$, is
stationary under the shift by $e$, ergodic by Theorem~\ref{thm:network}
and integrable by Lemma~\ref{lem:anchors}. The triangle inequality and
Kingman's subadditive ergodic theorem~\cite{Kingman} give
\begin{equation}\label{eq:king}
 \frac{T(0,me)}{m}\longrightarrow
 \rho_T=\inf_{m\in\N,\ m\ge1}\frac{\E T(0,me)}{m}
 \quad\text{almost surely and in }L^1 .
\end{equation}
Rotating both the field and the anchor rule leaves the right-hand side
unchanged. Write $c(\lambda)=\rho_{T_*}$ and $c_j(\lambda)=\rho_{T_j}$.

These constants are strictly positive. Except with probability at most
$Ce^{-c'm}$, both discrete anchors lie within $m/8$ of their prescribed
locations. The required displacement is then at least $3m/4$.
Using Lemma~\ref{lem:escape} at a fixed scale suitable for $\Lambda$,
and summing over $O((1+m)^2)$ possible starting squares, excludes
a full path of fewer than $b m q_n$ steps with probability tending to
one as $m\to\infty$, uniformly in large $n$, for some $b>0$. First take
$n\to\infty$ in the expectation for each $m$ by Lemma~\ref{lem:anchors},
then let $m\to\infty$ in~\eqref{eq:king}. This gives $c_j(\lambda)\ge
c(\lambda)\ge b$. Moreover
\begin{equation}\label{eq:cuttime}
 c_j(\lambda)\downarrow c(\lambda).
\end{equation}
For each $m$, convergence of the expectations follows by domination by
$T_0(0,me)$. Taking the infimum over $m$ bounds the decreasing limit
of $c_j(\lambda)$ from above by $c(\lambda)$.

\subsection{A comparison uniform in the length of the journey}

\begin{proposition}\label{prop:long}
For any row of~\eqref{eq:graphchoices}, any deterministic $L_n\to\infty$ and any
deterministic unit vectors $e_n$,
\begin{equation}\label{eq:long}
 Y_n=\frac{D_{G_n}(a_n(0),a_n(L_ne_n))}{L_n q_n}
 \longrightarrow \rho_T \qquad\text{in }L^1 .
\end{equation}
\end{proposition}

\begin{proof}
Write $\rho=\rho_T$. We first obtain a lower bound that applies to a path
with freely chosen exits.

\emph{One block.}
Fix $0<\zeta<\rho$. With the constants of Lemma~\ref{lem:reference},
choose $0<\tau<1/4$ so small that
$4A_0\tau<\zeta/4$ and $4C_0\tau<1/2$.
Call the block at $z$ fast if some $G_n$-path starts in $B(z,\tau M)$
and first exits $B(z,M)$ in fewer than $(\rho-\zeta)M q_n$ steps.
Denote the supremum of this probability over deterministic $z$ by
$p_{n,M}$. We claim that, through integer $M$,
\begin{equation}\label{eq:fastblocks}
 \lim_{M\to\infty}\limsup_{n\to\infty}p_{n,M}=0 .
\end{equation}

Choose a finite $\tau$-net $\{u_i\}$ of the unit circle. Every exit
vertex is within $2\tau M$ of some $z_i=z+Mu_i$ for fine meshes.
At $z$ and at all $z_i$ use the reference circuit and anchor connection
of Lemma~\ref{lem:reference} with radius $2\tau M$.
The starting circuit and each individual exit circuit are disjoint
by our choice of $\tau$ (Figure~\ref{fig:fast}).
A fast path must cross the first and then one of the latter.
The portion between these intersections, the two circuit arcs and the
two anchor connections give a path from $a_n(z)$ to $a_n(z_i)$.
The extra length is at most $4A_0\tau Mq_n$, so the resulting path
costs less than $(\rho-3\zeta/4)M q_n$.

\fig{fast}{fast}{For a fine mesh, the first exit vertex from $B(z,M)$ lies in
$B(z_i,2\tau M)$ for some $z_i=z+Mu_i$. Replace the dashed orange
ends by the thick green arcs and blue access paths to join $a_n(z)$
to $a_n(z_i)$. Only part of the cover is shown. The overshoot, at most
one mesh step, is exaggerated.}

For fixed $M$, lattice translation reduces any sequence of centers $z$
to offsets of size $O(\eta)$ from the origin. Lemma~\ref{lem:anchors}
allows these offsets. The closed-set bound for weak convergence, applied
along a sequence approaching the supremum, yields
\[
 \limsup_{n\to\infty}p_{n,M}
 \le o_M(1)+\sum_i
 \P\big\{T(0,Mu_i)\le(\rho-\zeta/2)M\big\}.
\]
The error is the probability that the circuit or connection construction
fails at some center. The net depends only on $\tau$, so~\eqref{eq:king}
proves~\eqref{eq:fastblocks}. The auxiliary circuits have served only to
bound this probability. The fast event itself is determined by the initial
states and clocks in $B(z,M+\delta_0+3\eta)$, for all large $n$.
This locality is essential for the next step.

\emph{Counting ways to travel unusually fast.}
Tile the plane by half-open squares of side $a=\tau M/2$. From the
starting square of a path, record the first exit from the radius-$M$
disk about its center, then repeat from the square of the exit vertex.
Stop when no further exit occurs. The overshoot at each exit is at
most $\eta$, and the exit vertex is within $a/\sqrt2<\tau M$ of its
square's center. Consecutive recorded centers are thus at most
$(1+2\tau)M$ apart when $\eta\le\tau M$.
From each recorded square skip forward to its last occurrence and keep
the next complete passage, if there is one. The retained passages have
disjoint step intervals and distinct starting squares. Their endpoint
vertices need not coincide with the starts of the next retained passages,
but their square centers agree. Hence for $h$ retained passages the net
displacement is at most
\[
 (1+2\tau)Mh+3M,
\]
including the initial offset and the unfinished passage.

There are at most $D_\tau\le C\tau^{-2}$ choices for the next square.
Color the squares periodically by the two coordinates of their indices
modulo $\lceil 6/\tau\rceil+1$. For $M$ sufficiently large and $n$ sufficiently
large, distinct squares of the same color have disjoint determining disks
because their centers are more than $3M$ apart. Write $s_\tau$ for the
number of colors. Fix a sequence of $h$ distinct starting squares and a
final square, and specify at least $\beta h$ of the starts, $0<\beta<1$.
The most frequent color among the specified squares occurs at least
$\beta h/s_\tau$ times. By independence, the probability that all specified
squares are fast is at most $p_{n,M}^{\beta h/s_\tau}$. Summing over all
sequences from one given square and all choices of specified starts gives
the bound
\[
 \sum_{h\ge h_0}\big(2D_\tau p_{n,M}^{\beta/s_\tau}\big)^h
\]
for the existence of a record of length at least $h_0$ with a proportion
at least $\beta$ of fast starts. This sum allows the record itself to be
chosen from the configuration.

Fix $0<t<\rho$. Choose $\zeta,\beta,\tau$ small enough to satisfy the
preceding requirements and
\[
 (1-\beta)(\rho-\zeta)/(1+2\tau)>\rho-t .
\]
Fix $M$ by~\eqref{eq:fastblocks} so the base of the preceding geometric
series is below $1/2$ for all large $n$. Put $L=L_n$. Except with probability
$Ce^{-c\sqrt L}$, the two anchors are each within $\sqrt L$ of their
prescribed locations. There are then at most $C(1+\sqrt L/a)^2$ possible
starting squares and every such record has length at least
\[
 h_0=\max\left\{0,\left\lceil\frac{L-2\sqrt L-3M}{(1+2\tau)M}
                 \right\rceil\right\}.
\]
The probability bound $Ce^{-c\sqrt L}+C(1+\sqrt L/a)^2\,2^{1-h_0}$
tends to zero. On the complementary event at least $(1-\beta)h_0$
retained passages each cost at least $(\rho-\zeta)M q_n$ steps.
Thus
\[
 Y_n\ge (1-\beta)(\rho-\zeta)Mh_0/L,\qquad
 \frac{Mh_0}{L}\longrightarrow \frac{1}{1+2\tau}.
\]
Our choice of parameters gives $\P(Y_n<\rho-t)\to0$.

\emph{The upper bound in mean.}
Pass to a subsequence with $e_n\to e$, and fix an integer $m\ge1$.
Lemma~\ref{lem:anchors} implies
\[
 \sup_{x\in\R^2}\left|
 q_n^{-1}\E D_{G_n}(a_n(x),a_n(x+me_n))-\E T(0,me)
 \right|\longrightarrow0 .
\]
Indeed, any putative sequence violating this assertion could be translated
by lattice vectors to offsets tending to zero. Insert anchors every $m$
units along the segment to $L_ne_n$. Sum the expected costs using the
triangle inequality, bounding the last piece by~\eqref{eq:moment}. This
gives
\[
 \E Y_n\le
 \frac{\lfloor L_n/m\rfloor}{L_n}\big(\E T(0,me)+o(1)\big)
 +\frac{C_m}{L_n}.
\]
Taking the infimum in~\eqref{eq:king} and using compactness of the unit
circle gives $\limsup_n\E Y_n\le\rho$ for the original sequence.
The lower tail bound gives $\E(\rho-Y_n)_+\to0$ since the integrand is
bounded by $\rho$. Thus $\E|Y_n-\rho|=\E Y_n-\rho+2\E(\rho-Y_n)_+\to0$.
\end{proof}

In particular, for the same long pair of anchors the ratio of the distance
at any vanishing cutoff to the full distance converges to one in probability.
We set the ratio to one when the two anchors coincide. By
Lemma~\ref{lem:reference} this event has probability at most
$2Ce^{-cL_n/3}$, since at least one anchor must be displaced by
more than $L_n/3$. For distinct anchors the claim follows because both
normalized distances converge to the same positive constant.

\subsection{Identification at fixed mesh and proof of the shape theorem}

We first work at a fixed sufficiently fine mesh. Distances in the next lemma
are in steps, while spatial coordinates are those of $\eta\T$.

\begin{lemma}[Fixed mesh]\label{lem:fixedmesh}
Let $G$ be a full or cutoff graph containing $H_{\rm r}$ in the
coupling, with deterministic time and, when applicable, deterministic cutoff.
It has a unique infinite cluster and a deterministic norm $\sigma_{n,G}$
in the rescaled plane. Conditional on the origin being in the infinite
cluster, the sets of vertices reachable from the origin in at most
$N$ steps, rescaled by $1/N$,
converge almost surely in Hausdorff distance to $\{\sigma_{n,G}\le1\}$.
For each unit $e$, without conditioning,
\begin{equation}\label{eq:anchormesh}
 \frac{D_G(a_n(0),a_n(Le))}{L}
 \xrightarrow[L\to\infty]{\P}\sigma_{n,G}(e).
\end{equation}
For the full graph with site density $p$, $\sigma_{n,G}=n\mu_p$.
\end{lemma}

\begin{proof}
The surrounding reference circuits on arbitrarily large scales force
every infinite component of $G$ to meet the infinite reference cluster.
The two basis shifts of the lattice generate an ergodic $\Z^2$
action on the independent site states, clocks and priorities.
The anchor rule and the construction of $G$ commute with these
shifts. Thus $d_a(v,w)=D_G(a_n(v),a_n(w))$ is a stationary
semimetric for this action. For fixed $n,v,w$ it has moments of all orders. In fact for large $s$ the
two anchors are surrounded by a common reference circuit in $B(v,Cs)$
except with probability $Ce^{-cs}$, by the geometric construction and
the displacement bound of Lemma~\ref{lem:reference}. The paths to their
first intersections with this circuit stay inside the disk. After loop
erasure the connection uses at most $O_n(s^2)$ steps. This also verifies
the Lorentz $L^{2,1}$ hypothesis of Bj\"orklund's theorem
\cite[Theorem~1.2]{Bjo}. It gives a deterministic seminorm
$\sigma=\sigma_{n,G}$ such that for each fixed $K$ almost surely
\begin{equation}\label{eq:bjlimit}
 \sup_{v\in\eta\T,\ |v|\le KN}
       |d_a(0,v)-\sigma(v)|=o(N).
\end{equation}
Here one applies the sublinear estimate outside a fixed disk and absorbs
the finite number of remaining terms.

For every lattice site $v$ in the same range, construct a reference
circuit surrounding $B(v,C_1\log N)$ and contained in
$B(v,C_2\log N)$, and require its interior to contain $a_n(v)$.
Choosing $C_1$ and then $C_2$ large makes the failure probabilities
summable over integer $N$ even after a union bound over $O_{n,K}(N^2)$
sites. Almost surely, eventually,
\[
 |a_n(v)-v|=O_n(\log N),\qquad
 D_G(v,a_n(v))=O_n((\log N)^2)\quad\text{if }v\in\cC_\infty(G).
\]
For the second bound take paths from $v$ and its anchor to their first
hits on the same circuit and count vertices in the disk.
Since $d_a(0,v)\ge n|a_n(v)-a_n(0)|$, first along lattice rays and then
by continuity $\sigma(x)\ge n|x|$. This proves nondegeneracy.
Equation~\eqref{eq:bjlimit} gives~\eqref{eq:anchormesh} upon replacing
$Le$ by a nearest lattice site $v$, for which $|v-Le|=O(\eta)$.
Since $D_G\le D_{\rm r}$ on $\cA_n$, the moment bound~\eqref{eq:moment}
implies $D_G(a_n(v),a_n(Le))/L\to0$ in probability at fixed $n$.

On $\{0\in\cC_\infty(G)\}$ the cost to $a_n(0)$ is finite.
If $w$ is reachable within $N$ steps, then $|w|\le N/n$ and
$d_a(0,w)\le N+o(N)$ uniformly in $w$. Thus $\sigma(w)\le N+o(N)$.
Conversely, for $\sigma(x)\le(1-\eps)N$ let $v$ be a nearest lattice
site. Uniformly over such $x$,
\[
 D_G(0,a_n(v))\le D_G(0,a_n(0))+d_a(0,v)
 \le (1-\eps)N+o(N),\qquad
 |a_n(v)-x|=O_n(\log N).
\]
Divide by $N$ and let $\eps\downarrow0$ to obtain the asserted shape.
For the full graph, multiplying positions by $n$ recovers the unit
lattice with the same number of steps. Hence $\sigma=n\mu_p$.
This argument gives existence of the ordinary fixed-$p$ shape for
every $p_c<p<1$. Indeed $r_{1/n}\to0$, so the time
$-\log(2(1-p))/r_{1/n}$ eventually exceeds $\lambda_{\rm r}$.
The case $p=1$ is the deterministic lattice.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shape}]
For any $\lambda_n\to\lambda>\lambda_{\rm r}$ and unit vectors $e_n$, we
claim that
\begin{equation}\label{eq:tscale}
 \frac{n}{q_n}\mu_{p_n(\lambda_n)}(e_n)\longrightarrow c(\lambda)>0 .
\end{equation}
For the $n$th full graph use~\eqref{eq:anchormesh} to choose deterministic
$L_n\ge n$ such that the probability of an error exceeding $1/n$ between
$Y_n$ and the left-hand side of~\eqref{eq:tscale} is less than $1/n$.
Proposition~\ref{prop:long} applies to this very choice of $L_n$.
This proves~\eqref{eq:tscale} without interchanging the large-distance
and small-mesh limits. The left-hand side also shows that $c(\lambda)$
is independent of all reference choices. We can therefore define it for
every $\lambda>0$ by choosing $\lambda_{\rm r}<\lambda$.

For $p\downarrow p_c$, put $t_p=-\log(2(1-p))$. Fix a sufficiently large integer $k_0$ and let $n=n(p)$ be
the least $2^k$ with $k\ge k_0$ for which
\[
 \lambda(p)=t_p/r_{1/n}\ \ge\ \lambda_0/4,
\]
where $\lambda_0$ is from Lemma~\ref{lem:escape}. We have $n(p)\to\infty$,
and Lemma~\ref{lem:rate} gives $r_{1/(2n)}/r_{1/n}\to2^{-3/4}$.
Minimality thus yields $\lambda(p)\in[\lambda_0/4,\lambda_0]$ for
all sufficiently small $p-p_c$. By construction $p_n(\lambda(p))=p$.

The choice of $\lambda_0$ in Lemma~\ref{lem:escape} uses the
free-endpoint estimate and is independent of the reference graph.
We may therefore take $0<\lambda_{\rm r}<\lambda_0/4$ and
$\Lambda\ge\lambda_0$. To prove uniform convergence
over directions, put
\[
 \Delta_p=\max_{|e|=1}\left|\frac{\mu_p(e)}{\mu_p(e_0)}-1\right|
\]
and choose a maximizer $e_p$, which exists by continuity.
Every sequence $p\downarrow p_c$ has a subsequence on which $n(p)$
is strictly increasing and $\lambda(p)$ converges to a positive limit.
Along this subsequence \eqref{eq:tscale} gives the same positive limit
for $e_p$ and $e_0$. Taking the ratio gives $\Delta_p\to0$ on this
subsequence, hence along the full limit. The radius of $\scaledshape$
in direction $e$ is $\mu_p(e_0)/\mu_p(e)$, the reciprocal of the
quotient in the definition of $\Delta_p$. Thus for $\Delta_p<1$,
\[
 \frac{1}{1+\Delta_p}\,\unitdisk
 \ \subseteq\ \scaledshape
 \ \subseteq\ \frac{1}{1-\Delta_p}\,\unitdisk .
\]
These inclusions give the Hausdorff convergence in~\eqref{eq:shape},
with the explicit upper bound $\Delta_p/(1-\Delta_p)$.
\end{proof}

\section{Time constants and fixed cutoffs}\label{sec:speed}

\subsection{Directional control and the scale of the chemical distance}

One can also obtain uniformity from convergence on a dense set of
directions. To see this, put $f_p(x)=\mu_p(x)/\mu_p(e_0)$.
By lattice symmetry, $f_p$ equals one at the six rotations of $e_0$
by multiples of $\pi/3$. Write a unit vector in any intervening sector
as a nonnegative combination of the two neighboring directions.
If $\theta\in[0,\pi/3]$ is its angle from the first direction, the
sum of the coefficients is
\[
 \frac{\sin(\pi/3-\theta)+\sin\theta}{\sin(\pi/3)}
 =\frac{\cos(\theta-\pi/6)}{\cos(\pi/6)}\le\frac{2}{\sqrt3}.
\]
The triangle inequality and homogeneity now give
$|f_p(e)-f_p(e')|\le(2/\sqrt3)|e-e'|$. Thus a finite angular net
suffices for any prescribed accuracy, uniformly in $p$.
The radius in direction $e$ of the normalized shape is $1/f_p(e)$.

The radial speed in the original lattice units is $1/\mu_p(e)$. The order of
$\mu_p(e)$ can be determined from the discrete estimates alone, before
identifying the limiting weighted network.

\begin{corollary}[Logarithmic exponent]\label{cor:log}
With $d=d_{\min}$ and the dyadic choice of $n=n(p)$ above,
\begin{equation}\label{eq:order}
 \mu_p(e)\asymp q_{n(p)}/n(p)
 \quad\text{uniformly for }|e|=1,\quad p\downarrow p_c .
\end{equation}
In particular,
\[
 \lim_{p\downarrow p_c}\sup_{|e|=1}
 \left|\frac{\log\mu_p(e)}{\log(1/(p-p_c))}
                   -\frac43(d-1)\right|=0 .
\]
\end{corollary}

\begin{proof}
For fixed $p$ and $n=n(p)$ divide the distance of the full graph between
$a_n(0)$ and $a_n(Le)$ by $Lq_n$, calling the result $Z_L$.
Lemma~\ref{lem:fixedmesh} gives convergence in probability to
$n\mu_p(e)/q_n$. For integer $L$, inserting anchors at unit intervals
and using~\eqref{eq:moment} gives $\E Z_L\le C$ uniformly in $p,e,L$.
Fatou's lemma along an almost surely convergent subsequence yields the
upper bound. If each anchor is within $L/8$ of its prescribed point,
a connecting path has displacement at least $3L/4$. As
$\lambda(p)\le\lambda_0$, Lemmas~\ref{lem:reference} and~\ref{lem:escape}
give
\[
 \P(Z_L<b_0/2)\le Ce^{-cL}+C(1+L)^2e^{-c'L}\longrightarrow0 .
\]
This proves the lower bound. Since $t_p\sim2(p-p_c)$ and
$r_{1/n}=n^{-3/4+o(1)}$, we obtain
\[
 \frac{\log n(p)}{\log(1/(p-p_c))}\longrightarrow\frac43,\qquad
 \frac{\log(q_n/n)}{\log n}\longrightarrow d-1 .
\]
The second limit uses $q_n=n^{d+o(1)}$. Multiply the two limits and
apply~\eqref{eq:order}.
\end{proof}

The limit in~\eqref{eq:tscale} also allows us to compare two different
densities on the same sequence of meshes.

\begin{corollary}[Regular variation]\label{cor:power}
Let $\gamma=4(d-1)/3$. Then $c(\lambda)=c(1)\lambda^{-\gamma}$
for every $\lambda>0$. For every fixed $t>0$,
\begin{equation}\label{eq:regular}
 \lim_{u\downarrow0}\ \sup_{|e|=|e'|=1}
 \left|\frac{\mu_{p_c+tu}(e')}{\mu_{p_c+u}(e)}-t^{-\gamma}\right|=0 .
\end{equation}
\end{corollary}

\begin{proof}
First $c$ is continuous on $(0,\infty)$. If $\lambda_k\to\lambda>0$,
choose strictly increasing $n_k$ such that
$n_k\mu_{p_{n_k}(\lambda_k)}(e_0)/q_{n_k}$ differs from $c(\lambda_k)$
by less than $1/k$, using~\eqref{eq:tscale} for each fixed $\lambda_k$.
Apply the same formula for moving times on this subsequence, filling
the intervening indices with $\lambda$. These approximations converge
to $c(\lambda)$, so $c(\lambda_k)\to c(\lambda)$.

For a fixed integer $R\ge2$, Lemma~\ref{lem:rate} and
\eqref{eq:fixedratio} give
\[
 \frac{r_{1/(Rn)}}{r_{1/n}}\longrightarrow R^{-3/4},
 \qquad \frac{q_{Rn}}{q_n}\longrightarrow R^d .
\]
The density $p_n(\lambda)$ equals
$p_{Rn}(\lambda r_{1/n}/r_{1/(Rn)})$. Applying~\eqref{eq:tscale} on
these two meshes and canceling the same time constant gives
\[
 c(R^{3/4}\lambda)=R^{1-d}c(\lambda).
\]
Taking ratios of integer dilations gives the same identity for positive
rational $R$, and continuity extends it to every $R>0$. This proves the
formula for $c$.

Finally choose $n=n(p_c+u)$ for both densities in~\eqref{eq:regular}.
Along a subsequence for which $\lambda(p_c+u)\to\lambda>0$,
the second time $t_{p_c+tu}/r_{1/n}$ tends to $t\lambda$.
Equation~\eqref{eq:tscale} applies with a reference time below both
limits and with arbitrary varying directions. The ratio tends to
$c(t\lambda)/c(\lambda)=t^{-\gamma}$ on every such subsequence, which
proves the uniform assertion.
\end{proof}

Regular variation permits a slowly varying factor. In particular,
\eqref{eq:regular} leaves open the existence of a finite positive limit
of $u^\gamma\mu_{p_c+u}(e)$.

\subsection{The shape with a fixed cutoff}

\begin{corollary}\label{cor:fixedcut}
Fix $0<\delta\le\delta_0$ and $\lambda_n\to\lambda>\lambda_{\rm r}$.
For $G_n=H_n(\lambda_n,\delta)$ let $\sigma_{n,G_n}$ be the norm of
Lemma~\ref{lem:fixedmesh}. For some $c_\delta^{\rm cut}(\lambda)>0$,
\[
 \sup_{|e|=1}\left|
 q_n^{-1}\sigma_{n,G_n}(e)-c_\delta^{\rm cut}(\lambda)\right|
 \longrightarrow0 .
\]
In particular, the sets $\sigma_{n,G_n}(e_0)\{x:\sigma_{n,G_n}(x)\le1\}$
converge in Hausdorff distance to $\unitdisk$. Moreover $c_\delta^{\rm cut}(\lambda)\downarrow c(\lambda)$
as $\delta\downarrow0$.
\end{corollary}

\begin{proof}
For $\delta=\delta_j$ take $c_\delta^{\rm cut}(\lambda)=c_j(\lambda)$.
For any other fixed $\delta$ insert this layer into the finite lists
of Theorem~\ref{thm:network}. The proof of Lemma~\ref{lem:anchors}
and the fixed-layer case of Proposition~\ref{prop:long} apply unchanged.
For each direction sequence select $L_n$ by~\eqref{eq:anchormesh} just
as in the proof of~\eqref{eq:tscale}. This proves the uniform convergence
and the same radial inclusions prove the shape assertion. Monotonicity
between consecutive dyadic levels and~\eqref{eq:cuttime} give the last
claim.
\end{proof}

\paragraph{Scope of the metric convergence.}
Theorem~\ref{thm:cutoff} and Lemma~\ref{lem:anchors} concern distances
between selected points. The extension in Remark~\ref{rem:metric}
requires additional estimates to approximate arbitrary vertices,
including the tips of long branches, in intrinsic distance.
For the shape theorem the short circuits of Lemma~\ref{lem:reference}
suffice. They allow us to test a path whose exit depends on the
configuration against a finite list of prescribed pairs of anchors.

\FloatBarrier
\appendix
\section{Fixing the normalization of the critical metric}\label{app:scale}

We explain how to fix a common scale for all clusters and compare it
across meshes. We use $q_n$ from \eqref{eq:q} first. The last paragraph
gives an alternative scale sufficient for Theorem~\ref{thm:shape}.

\paragraph{Fixing the scale in a joint limit.}
For $q_n$ we take the full-sequence metric convergence in the unit
rhombus as an input \cite[Theorem~1.1, (3.4)--(3.5) and Corollary~3.13]{DMMY}.
In the joint coupling of Lemma~\ref{lem:jointbox}, uniqueness and local
absolute continuity give one deterministic multiplier for all clusters
in each subsequential limit \cite[Section~8.8]{DMMY}, \cite{MY}.
One marginal law determines that multiplier.

Let $Y$ be the intrinsic diameter, in a fixed canonical normalization,
of the cluster ranked first by projected diameter in \cite{DMMY}.
Compactness gives $Y<\infty$, and RSW gives $\P(Y>0)>0$, since
a crossing forces positive projected diameter in the limit.
Intrinsic diameter varies by at most the distortion of a correspondence.
The cited marginal convergence thus fixes the law of $cY$ for any
subsequential multiplier $c$. This fixes $c$ itself, since
$c\mapsto\E[cY/(1+cY)]$ is strictly increasing on $(0,\infty)$.
We never pass a quantile through a weak limit.

\paragraph{A comparison on the same lattice sites.}
For every fixed integer $R\ge2$ we use
\begin{equation}\label{eq:fixedratio}
                   q_{Rn}/q_n\longrightarrow R^d .
\end{equation}
Here $d=d_{\min}$ is the dilation exponent of the geodesic metric,
denoted by $\beta_{\rm geo}$ in \cite{DMMY}. The limit follows from
\cite[(10.1)]{DMMY} by letting the exponent error tend to zero at fixed $R$. We give a second derivation by
identifying the same clusters in two boxes.

Sample critical percolation on $\Lambda_{Rn}$ and restrict it to the
first $n$ rows and columns. Multiply all positions by $R$. The small
box now has the law of $\Lambda_n$ and both boxes have mesh $1/n$.
Their geometric rhombi have side lengths $1$ and $R$.
Fix concentric open disks $U,V$ with $\overline U\subset V$ and
$\overline V$ in the interior of the smaller rhombus. For a small $a>0$ put
\[
 M_n(U,a)=\max\{\diam_{D_C}C:C\text{ is a full cluster of either color},\
                    C\subset U,\ \diam C>a\},
\]
where $C$ is a component in the box before restricting to $U$.
The first diameter is intrinsic, the second Euclidean, and the empty
maximum is zero. Write $M_n=M_n(U,a)$. The two boxes give exactly
the same $M_n$ for large $n$.
Indeed, every neighbor of a site in $U$ is in the small box, so a
cluster lying entirely in $U$ cannot grow on adding the outer sites.

With probability bounded below, an open crossing in a small rectangle
inside $U$ has diameter greater than $2a$, a closed circuit in $U$
surrounds that rectangle, and a further closed circuit surrounds
$\overline V$ inside the small box. Choose the three regions disjoint
and with positive margins, and apply RSW. Call this event $E_n$.
The inner closed circuit confines the open cluster of the crossing
to $U$. This cluster has diameter greater than $2a$, so it contributes
to $M_n$. The outer circuit ensures that the two boxes have identical
ordered interface loops visiting a neighborhood of $\overline V$, as in Lemma~\ref{lem:shields}.

Along any subsequence take a further joint limit of the two unit-box
configurations, their interfaces, their projected metric clusters
and $\ind_{E_n}$. In the large box dilate only the projections and
interfaces by $R$ after taking the unit-box limit. Only the unit-box identification in Lemma~\ref{lem:jointbox} is
needed here. It precedes the rescaling to general boxes, so there is
no use of \eqref{eq:fixedratio} at this step. We may choose $a$ and the radius of $U$
at continuity points for both lists of projected clusters. Indeed,
above any positive diameter threshold the lists are almost surely
finite, so only countably many thresholds or radii are excluded.
The margins in the construction of $E_n$ allow these choices.
By convergence with projections the two normalized maxima
$M_n/q_n$ and $M_n/q_{Rn}$ then converge jointly to finite limits
$M$ and $M'$. Both are positive on the limiting success event,
since a cluster of positive projected diameter has positive intrinsic
diameter.

On that event the limiting strands in $V$ agree, by the ordered-loop
argument of Lemma~\ref{lem:shields}. A full cluster contained in $U$
is precisely an internal component in $V$ contained in $U$. Indeed,
a geodesic continuing outside $V$ would first have to leave $U$
inside that component. Thus locality and scale covariance
\cite[Theorems~1.7 and~1.8]{MY} give $M=R^d M'$ there. The factor
$R^d$ restores the metric scale after dilation of the large-box
projection. On an almost surely convergent realization, the
deterministic ratio $q_{Rn}/q_n=(M_n/q_n)/(M_n/q_{Rn})$ therefore
tends to $R^d$ on an event of positive probability. This fixes the
limit of that numerical subsequence. Since the starting subsequence
was arbitrary, \eqref{eq:fixedratio} follows.

\paragraph{Comparison within a dyadic interval.}
We do not need monotonicity of $q_n$. Let $P_k(b)$ be the probability
that $\Lambda_k$ contains two open sites at Euclidean separation
at least $1/3$ and in-box distance at most $bq_k$. Then
$\lim_{b\downarrow0}\limsup_{k\to\infty}P_k(b)=0$. This is the unit-box argument for
\eqref{eq:criticalfast}. The number of clusters of diameter at least
$1/3$ is tight by RSW and BK, and on each limiting compact metric
cluster the minimum distance for such pairs is strictly positive
by continuity of the projection.

For $m\le k\le2m$, embed the first $m$ rows and columns in
$\Lambda_k$. By RSW and the simultaneous H\"older bound in the
$m$-box, with probability at least $\rho>0$ there is an open
left-to-right crossing of this subbox of length at most $Cq_m$.
Its endpoints are separated by at least the perpendicular distance
between its lateral sides, $\sqrt{3}(m-1)/(2k)\ge1/3$ for large $m$.
Fix $b>0$ so that $P_k(b)<\rho$ for all large $k$. We must have
$Cq_m>bq_k$, since otherwise the crossing would give $P_k(b)\ge\rho$.
Applying $q_k\le C' q_m$ to
$k\le 2m\le 2k$ gives $q_{2m}\le C' q_k$. Equation~\eqref{eq:fixedratio}
with $R=2$ now yields $q_k\asymp q_m$ throughout the interval.

\paragraph{An alternative normalization for the disk theorem.}
We can also fix the common factor by a bounded continuous test on
macroscopic clusters. This route uses the tightness and subsequential
identification arguments in \cite[Sections~3.2, 3.3 and~8]{DMMY} without
assuming full-sequence convergence for the quantile $q_n$.

Choose a continuity threshold $a_0\in(0,1/2)$ for the projected
diameters in the unit rhombus. Let $Z_n^{\max}$ be the maximum
intrinsic diameter in steps over clusters of either color in
$\Lambda_n$ of Euclidean diameter greater than $a_0$. Include boundary
clusters and set the empty maximum to zero. On $\mathcal E_n$ the two
distinguished sites lie in an open crossing cluster, whose diameter
is at least $\sqrt3(n-1)/(2n)>a_0$ for large $n$. As $X_n$ already
has the conditional law, the definition of the lower quantile gives
\[
 \P(Z_n^{\max}\ge q_n)
 \ \ge\ \P(\mathcal E_n)\P(X_n\ge q_n)\ \ge\ c_*\mathfrak p .
\]

Along any subsequence take a further joint limit in the auxiliary
path spaces of \cite[Proposition~3.2]{DMMY}. At this stage the
rescaled graph distances are continuous pseudometrics on these
spaces. Their suprema converge, since the functions on pairs converge
uniformly along the correspondences. The number of clusters above
$a_0$ is tight by RSW and BK as in Lemma~\ref{lem:jointbox}. Truncating
the ranked list and then increasing its length proves convergence
in law of $Z_n^{\max}/q_n$ along this subsequence. By the closed-set
bound the limit is at least one with probability at least
$c_*\mathfrak p$.

This rules out collapse. Indeed, in the zero case of
\cite[Proposition~2.13]{DMMY}, local absolute continuity would force
all limiting graph distances to vanish, as in the opening argument of
\cite[Lemma~8.11]{DMMY}. The identification in
\cite[Sections~8.6 and~8.8]{DMMY} and uniqueness in \cite{MY} now
give one positive deterministic factor $c$ on this subsequence. In
particular the limit of the maximum has law $cZ^{\max}$, where
$Z^{\max}$ is the same maximum in a fixed canonical normalization.

Fix $0<\beta<c_*\mathfrak p/2$. Define $\widehat q_n$ for large $n$
by the unique positive solution of
\[
 \E\left[\frac{Z_n^{\max}}{Z_n^{\max}+\widehat q_n}\right]=\beta .
\]
The left-hand side is continuous and strictly decreasing in the
positive scale, exceeds $\beta$ at $q_n$ and tends to zero at infinity.
Similarly $\P(Z^{\max}>0)\ge c_*\mathfrak p$ gives a unique solution
$s>0$ to the analogous equation for $Z^{\max}$. Along the subsequence,
test at $(cs\pm\eps)q_n$ for $0<\eps<cs$. Weak convergence applied to
the two bounded continuous functions places the solution between
these two scales for all large $n$. Hence $\widehat q_n/q_n\to cs$.

Every subsequence has a further subsequence with such a finite,
positive limit. Thus $\widehat q_n\asymp q_n$, and division by
$\widehat q_n$ gives the canonical metric divided by $s$ on every
subsequence. The factor $c$ has canceled. The two box comparisons
above now apply to $\widehat q_n$, giving \eqref{eq:fixedratio}
and \eqref{eq:dyad} for this scale. In particular the dyadic bounds
give $\widehat q_n=n^{d+o(1)}$. The bounds on critical paths
transfer by comparability. We may therefore use $\widehat q_n$
throughout the proof of Theorem~\ref{thm:shape}. The normalization
cancels in the ratio of directional time constants.

Comparability alone does not transfer exact limits from $\widehat q_n$
to $q_n$. For limits stated with $q_n$, such as \eqref{eq:scalesummary},
we use the full-sequence input at the start of this appendix.

\FloatBarrier
\phantomsection
\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
\begingroup
\fontsize{10.2pt}{13pt}\selectfont
\hyphenpenalty=10000 \exhyphenpenalty=10000
\noindent This work is supported by the National Natural Science Foundation of China (No.~12288201) and the Key Laboratory of Random Complex Structures and Data Science, CAS (No.~2008DP173182).\par
\endgroup

\phantomsection
\section*{AI Use Statement}
\addcontentsline{toc}{section}{AI Use Statement}
\begingroup
\fontsize{10.2pt}{13pt}\selectfont
\hyphenpenalty=10000 \exhyphenpenalty=10000
\noindent The author proposed the main proof strategy and guided \mbox{ChatGPT-6.2 Astra} in working out the details and generating the manuscript. Some of the details have been verified by the author, while others remain to be checked. The author takes full responsibility for the content of the paper, and will submit a more readable version.\par
\endgroup

\clearpage
\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection
\endgroup

\end{document}